\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\ifdefined\pdfglyphtounicode
  \newcommand{\mapdelimiters}[1]{%
    \pdfglyphtounicode{parenleft#1}{0028}\pdfglyphtounicode{parenright#1}{0029}%
    \pdfglyphtounicode{bracketleft#1}{005B}\pdfglyphtounicode{bracketright#1}{005D}%
    \pdfglyphtounicode{braceleft#1}{007B}\pdfglyphtounicode{braceright#1}{007D}%
    \pdfglyphtounicode{radical#1}{221A}}
  \mapdelimiters{big}\mapdelimiters{Big}\mapdelimiters{bigg}\mapdelimiters{Bigg}
  \pdfglyphtounicode{integraltext}{222B}\pdfglyphtounicode{integraldisplay}{222B}
  \pdfglyphtounicode{summationtext}{2211}\pdfglyphtounicode{summationdisplay}{2211}
  \pdfglyphtounicode{producttext}{220F}\pdfglyphtounicode{productdisplay}{220F}
\fi
\usepackage[a4paper,left=24mm,right=24mm,top=24mm,bottom=24mm,headheight=15pt,headsep=9mm]{geometry}
\usepackage{xcolor,tikz,needspace,booktabs}
\usepackage[unicode,colorlinks,allcolors=blue!38!black]{hyperref}
\hypersetup{pdftitle={Goldberg's second constant and the cost of finite degree},pdfauthor={Mingchang Liu}}
\definecolor{ink}{HTML}{163C53}
\definecolor{jade}{HTML}{086B65}
\definecolor{sand}{HTML}{9D4522}
\DeclareMathOperator{\arccot}{arccot}
\newcommand{\D}{\mathbb D}
\newcommand{\HH}{\mathbb H}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\dd}{\mathrm d}
\newcommand{\arcosh}{\operatorname{arcosh}}
\newcommand{\Log}{\operatorname{Log}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\av}[1]{\langle #1\rangle}
\newcommand{\wt}{\operatorname{wind}}
\newcommand{\lead}[1]{\par\needspace{3\baselineskip}\smallskip\noindent\textbf{#1}\enspace}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{prop}[lemma]{Proposition}
\newtheorem{cor}[lemma]{Corollary}
\allowdisplaybreaks[1]
\title[Goldberg's second constant and the cost of finite degree]{Goldberg's second constant and the cost of finite degree}
\author{Mingchang Liu}
\date{}
\begin{document}
\begin{abstract}
Let $f$ be holomorphic in the unit disk, with finite, positive and
unequal numbers of zeros and $1$-points, counted with multiplicity.
We prove that the largest modulus of these points is at least
$\mu\approx0.0252896$. Thus Goldberg's second constant is $A_2=\mu$,
as conjectured by Bergweiler and Eremenko. Up to rotation and
exchange of values, the only extremal is their covering with a
double zero and a simple $1$-point.
A degree bound $d$ increases the optimal radius by order $1/d$ for
rational functions and $(\log d)/d$ for polynomials. The same orders
govern the deficit in Landau's derivative inequality.
\end{abstract}
\maketitle
\setlength{\abovedisplayskip}{8pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{8pt plus 2pt minus 2pt}
\setlength{\belowdisplayshortskip}{5pt plus 2pt minus 2pt}

\section{Introduction}

For $f(z)=z/t$ the zero and the $1$-point both approach the origin as
$t\downarrow0$. Can this happen when the two counts differ?

Let $\mathcal F_2$ consist of the functions holomorphic in the unit disk
$\D$ with finite, positive and unequal numbers of zeros and $1$-points,
counted with multiplicity. Call these points the \emph{marks} of $f$.
Goldberg's second constant is
\[
 A_2=\inf_{f\in\mathcal F_2}\rho(f),\qquad
 \rho(f)=\max\{|z|: f(z)\in\{0,1\}\}.
\]
Goldberg~\cite{Goldberg} proved that $A_2>0$ and that polynomials
have the same infimum. After work of Blondel, Rupp and
Shapiro~\cite{BRS} and Batra~\cite{Batra04,Batra}, Bergweiler and
Eremenko~\cite[Theorems~1.3--1.5]{BE} obtained $A_2>0.00587$ and
solved the problem for functions with just two marks. Their extremal function
$h$ has a double zero at $-\mu$ and a simple $1$-point at $\mu$, where
$\mu\approx0.0252896$. It covers $X=\C\setminus\{0,1\}$ on the disk
punctured at these two points. They conjectured that allowing
more marks cannot decrease the radius. We use the arXiv numbering
in~\cite{BE}.

\begin{theorem}\label{th:gold}
We have $A_2=\mu$. Equality holds precisely for $h(e^{i\alpha}z)$ and
$1-h(e^{i\alpha}z)$, $\alpha\in\R$.
\end{theorem}

Could splitting the double point decrease the radius? Fix the simple
point and use pseudohyperbolic distance. Write
\[
 \sigma(z,w)=\left|\frac{z-w}{1-\bar w z}\right|,\qquad
 s=\sigma(-\mu,\mu)=\frac{2\mu}{1+\mu^2}.
\]

\begin{theorem}[Prescribed zero]\label{th:center}
Suppose $f$ is holomorphic in $\D$, its only zero is simple and occurs
at $z_0$, and the total order of its $1$-points is finite and at least two.
Then
\[
                    \max_{f(a)=1}\sigma(z_0,a)\ge s .
\]
Equality holds precisely for $1-h\circ T$, with $T$ an automorphism
of $\D$ taking $z_0$ to $\mu$.
\end{theorem}

Near the minimum one value occurs just once (Lemma~\ref{le:general}).
Writing $\rho=\rho(f)$, we have $\sigma(z_0,a)\le 2\rho/(1+\rho^2)$,
so Theorem~\ref{th:center} gives the radius bound in Theorem~\ref{th:gold}.
Moving the center to 0 gives the same bound for the smallest enclosing
pseudohyperbolic disk. The real function $1-h$ attains it, answering
Eremenko's first two questions in~\cite{Eq}.

For $z_0=0$, Eremenko~\cite{Es} asks how small $|a|$ can be for the
pairs $a,\bar a$ and $a,-a$. For distinct conjugates the infimum is
$s$, approached only by coalescence. For opposite points it is larger.
The real-symmetric case $\pm it$ is the Belgian chocolate
problem~\cite[item~3]{Eq}, studied in~\cite{ML,JWY}.

\lead{The cost of finite degree.}
The rational map of degree four
\[
 \left(\sqrt2\left(\frac{1+z}{1-z}\right)^2-1\right)^2
 \quad\text{has just two marks, at}\quad
 \pm\frac{2^{1/4}-1}{2^{1/4}+1}.
\]
Its radius is about $0.0864$. How fast can the best radius approach $\mu$?

Write $V_d,R_d,P_d$ for the infima of $\rho$ in $\mathcal F_2$
with valence, rational degree or polynomial degree at most $d$,
respectively. Valence is $\sup_{w\in\C}\#f^{-1}(w)$, with multiplicity.
We allow poles on $\partial\D$. The class for $A_3<A_2$
in~\cite[(1.1)]{BE} also allows poles in $\D$.

\begin{theorem}\label{th:degree}
As $d\to\infty$,
\[
 V_d-\mu\asymp R_d-\mu\asymp\frac1d,\qquad
 P_d-\mu\asymp\frac{\log d}{d}.
\]
The rational upper bound holds for Belyi maps, with all critical
values in $\{0,1,\infty\}$.
\end{theorem}

Eremenko~\cite[item~4]{Eq} conjectures that at each degree the
rational extremals are Belyi maps with a double $1$-point. Our examples
have both properties up to exchange of values. The exact minimum is unknown in general.

\lead{Why fix the zero?}
Near equality, an annulus estimate reduces the problem to a simple
zero and two occurrences of the value~1. If these are distinct, the
annulus forces a critical point. Varying its value at a minimum
constrains a holomorphic logarithm at all three marks. Interpolating
at the $1$-points and evaluating at the fixed zero cancels the affine
part. The residues force a larger error than is possible (\S\S\ref{sec:ring}--\ref{sec:extremal}).

With excess $\epsilon$ in Theorem~\ref{th:center}, the $1$-points may be
of order $\sqrt\epsilon$ apart. Merging them changes $f$ by only
$O(\epsilon)$ on compact sets (\S\ref{sec:stability}). The merged
map lifts through the extremal cover. Rational maps can put poles at
its cusps. Polynomials lose order $1/d$ on each of logarithmically
many scales. Adapting the contour and nodes to these scales gives the
matching bound (\S\S\ref{sec:rational}--\ref{sec:upper}).
We apply both estimates to prescribed marks and to Landau's inequality
(\S\ref{sec:applications}).

\section{The covering and a surrounding annulus}\label{sec:ring}

Let $\Lambda:\HH\to X$ be the modular covering of the twice punctured
plane, with cusp values $0,1,\infty$ at $\infty,0,1$, respectively.
Its deck group $\Gamma(2)\subset\mathrm{PSL}_2(\mathbb Z)$ is free
on the positive loops
\[
 A=\begin{pmatrix}1&2\\0&1\end{pmatrix},
 \qquad B=\begin{pmatrix}1&0\\-2&1\end{pmatrix}
\]
about 0 and 1. The quotient by $\langle A^2,B\rangle$ is the twice
punctured disk of $h$~\cite[\S\S6--7]{BE}. The extremal of
Theorem~\ref{th:center} with zero at 0 and double $1$-point at $s$ is
\begin{equation}\label{eq:normalized}
                 g(z)=1-h\left(\frac{\mu-z}{1-\mu z}\right).
\end{equation}

\subsection{Width and trace}
After exchanging the values if necessary, let their total
multiplicities be $m>n$. A positively oriented simple loop enclosing all marks maps to a
word $M$ up to conjugation. Write $\ell$ for its cyclically reduced
length and $T$ for its absolute trace. The exponent sums $m,n$ give
$\ell\ge m+n$ and exclude peripheral words, so $M$ is hyperbolic.

The trace of the product of letters $A^{\pm1},B^{\pm1}$ is
$2-4mn\bmod16$. Expand each letter as $I$ plus its off-diagonal part.
Odd products of these parts have trace zero, quadratic terms sum to
$-4mn$, and higher even terms vanish modulo 16. Thus $T\equiv2\bmod4$.
By~\cite[Theorem~3.1]{BE},
\begin{equation}\label{eq:trace}
 T\ge2\ell,\qquad T\ge4\ell-6\quad\text{if $\ell$ is even}.
\end{equation}
Inversion preserves $T$ and changes the windings to $-m,n-m$,
those of $1/f$ and $(1-f)/f$ about 0. The new word has length at
least $2m-n$, so $T\ge4m-2n$.

Write $D$ for the logarithmic width of an annulus separating the
marks from $\partial\D$, so $D=\log(R/r)$ for $r<|z|<R$.
Delete the segments from 0 to the marks. If these give at most $k$
slits of lengths at most $r$, the remaining annulus has
\begin{equation}\label{eq:star}
 D\ge D_k(r):=\log(1/r)+\frac2k\log(1+\sqrt{1-r^{2k}}).
\end{equation}
Extend the slits to length $r$ and add slits if necessary. For
$k\ge2$, Dubinin's dissymmetrization~\cite[Lemma~1.4 and Theorem~1.10]{Dubinin}
moves equally spaced slits onto these rays without increasing
capacity. Thus the equally spaced slits minimize the width
(cf.~\cite[\S5]{BE}).

Raising to the $k$th power multiplies this width by $k$, leaving
one slit $[0,t]$, $t=r^k$. The automorphism $(z-b)/(1-bz)$ centers the slit at
$[-b,b]$ with $b=t/(1+\sqrt{1-t^2})$. For $1<|\xi|<(1+\sqrt{1-b^2})/b$
the Joukowski map $\xi\mapsto b(\xi+\xi^{-1})/2$ embeds the annulus in
the slit disk as ellipses around $[-b,b]$ with major semiaxis below 1. Since $b\le t$,
$(1+\sqrt{1-b^2})/b\ge(1+\sqrt{1-t^2})^2/t$, proving~\eqref{eq:star}.

\subsection{Two strip estimates}
Set $\kappa=\kappa_T=\arcosh(T/2)/\pi$ and $W=W(T)=\pi/\kappa$.
Lifting to the cyclic cover determined by $M$ gives $D\le W$. We
will sharpen this bound and count critical points using the fact
that $f$ extends through the inner boundary.

Write $S_L=\{v:0<\Re v<L\}$. Let
$Z:S_D/(2\pi i\mathbb Z)\to\D$ parametrize our annulus conformally, with the outer end on the right.
An upward period has monodromy $M$.
Since $M$ has translation length $2\pi\kappa$, choose a real
M\"obius map $S$ of $\HH$ with $S(e^{-2\pi\kappa}\xi)=M S(\xi)$. The covering
$F(w)=\Lambda(S(e^{i\kappa w}))$ from $S_W$ to $X$ has period $2\pi i$.
For the hyperbolic density $\lambda_X$ of curvature $-1$,
\[
           \lambda_X(F(w))|F'(w)|=\frac{\kappa}{\sin(\kappa\Re w)}.
\]
Lift $f\circ Z$ first through $\Lambda$ with the chosen monodromy,
then use the coordinate $S(e^{i\kappa w})$. This gives a holomorphic
$w:S_D\to S_W$ with
\[
       f(Z(v))=F(w(v)),\qquad w(v+2\pi i)=w(v)+2\pi i .
\]
Put $u=\Re w$, $v=x+iy$ and denote the mean over one period in $y$
by brackets. Then $\av{u_x}=\av{(\Im w)_y}=1$, so
$0<\av u=x+\beta<W$ for a constant $\beta$, proving $D\le W$.

Both refinements use $p=\wt F'(w(x+iy))$ over one upward period.
Since $F'$ is periodic and never vanishes, we can deform the path to
the midline of $S_W$. Its image is the closed geodesic of $M$, so $p$
counts the turns of its tangent $iF'$. For the words of
Lemma~\ref{le:index} we have $p=m$. The flux bound then uses
only the smaller multiplicity $n$, while the middle-line estimate
detects the critical point needed in \S\ref{sec:variation}.

\begin{lemma}\label{le:flux}
If $m+n-p\le e$ for some $e>0$, then
\begin{equation}\label{eq:flux}
 D\le W-\kappa^{-1}\arctan(\kappa/e).
\end{equation}
\end{lemma}
\begin{proof}
Let $\Omega_x$ be the domain inside $y\mapsto Z(x+iy)$. We compute the
outward flux of $\log\lambda_X(f)$ across this curve in two ways,
dividing by $2\pi$. Off the marks we have
$\Delta\log\lambda_X(f)=\lambda_X(f)^2|f'|^2$. At distance $t$ from a
mark of order $j$, the cusp expansion gives
$-j\log t-\log\log(1/t)+O(1)$ for the logarithm and
$-j/t+O(1/(t\log(1/t)))$ for its radial derivative. The area density is integrable near the marks and regular at
unmarked critical points. Excising disks of radius $t$, each inner
boundary contributes $2\pi j+o(1)$, so the normalized outer flux is
the normalized area integral minus $m+n$.

In the strip the same flux is the mean $x$-derivative of
\[
 \log\lambda_X(f(Z(v)))=\log\kappa-\log\sin(\kappa u(v))
                         -\log|F'(w(v))|,
\]
by conformal invariance of flux. By the Cauchy--Riemann equations,
$\av{\partial_x\log|F'(w(v))|}=\av{\partial_y\arg F'(w(v))}=p$. Thus the flux is $-C-p$, where
$C(x)=\kappa\av{\cot(\kappa u)u_x}$. Equating the two fluxes gives
\[
 C(x)=m+n-p-\frac{1}{2\pi}\int_{\Omega_x}\lambda_X(f)^2|f'|^2\,\dd A\le e.
\]
Differentiating $C$ and integrating $u_{xx}=-u_{yy}$ by parts in $y$ gives
\[
 -C'=\kappa^2\av{(1+\cot^2(\kappa u))|\nabla u|^2}\ge\kappa^2+C^2 .
\]
The two terms dominate $\kappa^2\av{u_x}^2=\kappa^2$ and $C^2$ by
Cauchy--Schwarz. Thus $(\arccot(C/\kappa))'\ge\kappa$. Integrating from $\varepsilon$ to
$D-\varepsilon$ gives
$\kappa(D-2\varepsilon)\le\pi-\arctan(\kappa/e)$, since $C\le e$
and the angle lies in $(0,\pi)$. Let $\varepsilon\downarrow0$.
\end{proof}

\begin{lemma}\label{le:mid}
Put $v_0=e^{-D/2}$. On the middle line
\begin{equation}\label{eq:mid}
 |u_x(D/2,y)-1|\le \frac{2(W-D)v_0}{(1-v_0^2)(1-v_0)^2}.
\end{equation}
If the bound is less than 1, $f'$ has $p-1$ zeros with multiplicity
inside the middle curve.
\end{lemma}
\begin{proof}
On the substrip $\varepsilon\le x\le D-\varepsilon$, the two nonnegative
boundary functions $u(\varepsilon,y)$ and $W-u(D-\varepsilon,y)$
have means summing to $W-D+2\varepsilon$. Their Fourier coefficients
at frequency $j\ne0$ contribute to the middle derivative with common
multiplier $-|j|/(2\sinh(|j|(D-2\varepsilon)/2))$. Each coefficient is bounded by the corresponding mean.
As $\varepsilon\downarrow0$, these bounds sum to
\mbox{$2(W-D)\sum_{j\ge1} jv_0^j/(1-v_0^{2j})$}, at most the right side
of~\eqref{eq:mid}. If this is less than 1, $\Re w'>0$ on the
middle line, so $\wt w'=0$. The tangent $iZ'$ turns once around
the positive Jordan curve. From $f'(Z)Z'=F'(w)w'$ we obtain
$\wt f'(Z)=p-1$, as required.
\end{proof}

\subsection{The tangent winding}
Put $\Pi=-AB$, the positive-trace parabolic fixing $1\in\partial\HH$.
The sign matters when we follow a continuous argument.
\begin{lemma}\label{le:index}
Let $m>n\ge1$. If $M$ is conjugate to $A^{m-n}\Pi^n$ in the deck
group, then $p=m$.
\end{lemma}
\begin{proof}
Take $M=A^{m-n}\Pi^n$. Conjugation does not change the projected axis.
Since $(\Pi-I)^2=0$,
\[
 \Pi^n=\begin{pmatrix}1+2n&-2n\\2n&1-2n\end{pmatrix},
 \qquad \operatorname{tr} M=2+4n(m-n)>2 .
\]
Fix $l=\log\Lambda'$ on $\HH$. For $G=A^{m-n},\Pi^n,M$ with bottom
row $(c,d)$ the quantity
\[
 k(G)=\frac{l(G\xi)-l(\xi)-2\Log(c\xi+d)}{2\pi i}
\]
is an integer independent of $\xi\in\HH$ by automorphy and continuity.
Here $\Log$ is principal.

Follow $\gamma(t)=G^t\xi$, $0\le t\le1$, using positive eigenvalues.
Differentiating $\gamma(t+u)=G^t(\gamma(u))$ at $u=0$ gives
$\gamma'(t)=\gamma'(0)/(c_t\xi+d_t)^2$, where $(c_t,d_t)$ is the
bottom row of $G^t$.
For the two parabolics $c_t=tc$. For $M$, diagonalization gives
$c_t=c\sinh(t\lambda)/\sinh\lambda$ with eigenvalues $e^{\pm\lambda}$.
Thus $c_t\xi+d_t$ is in $\HH$ for $c>0$ and $t>0$, and equals 1 for
the translation. The argument change before projection is exactly
$-2\arg(c\xi+d)$. Hence $k(G)$ counts the tangent turns of
$\Lambda\circ\gamma$. For $G=M$ take $\xi$ on the axis.
The upward period corresponds to the dilation $e^{-2\pi\kappa}$,
conjugate by our choice of $S$ to $M$ in this direction. Thus $k(M)=p$.

Near the cusp over 0, $A^{m-n}$ gives $m-n$ positive turns.
In the coordinate $-1/(\xi-1)$ the action of $\Pi$ is translation by
$-2$. The cusp parameter therefore turns clockwise. Its image under
$\Lambda$, which has a simple pole in that parameter, turns
counterclockwise, giving $k(\Pi^n)=n$. Finally $M$ and $\Pi^n$ have the same bottom row. Evaluating $k(A^{m-n})$
at $\Pi^n\xi$ makes the logarithms telescope exactly, so
$p=k(A^{m-n})+k(\Pi^n)=m$.
\end{proof}

\section{The possible configurations}\label{sec:counts}

We first find a value taken just once, then put its preimage at 0.
We use \mbox{$s<r_*:=0.0508$}, hence $\mu<0.026$.
The case of three $1$-points needs this precision.
Appendix~\ref{app:separation} proves the bound on $s$ by harmonic
measure, independently of the quoted decimal value of $\mu$.

\begin{lemma}\label{le:general}
If $f\in\mathcal F_2$ and $\rho(f)\le0.026$, the smaller of the two
total orders is one.
\end{lemma}
\begin{proof}
The round annulus gives $D\ge\log(1/0.026)>W(18)$, so $T\le14$
and $m+n\le\ell\le7$ by~\eqref{eq:trace}. There are at most seven slits,
so $D\ge D_7(0.026)>3.84>W(14)$ for the slit annulus. Now $\ell\le5$.
If $n\ge2$, we must have $(m,n)=(3,2)$ and $\ell=5$. All letters are
positive. The words $A^3B^2$ and $A^2BAB$ have absolute traces 22 and
10, respectively. The latter is $A\Pi^2$, so Lemma~\ref{le:index} gives $p=3$.
Then~\eqref{eq:flux} with $e=2$ gives $D<3.83$, whereas
$D\ge D_5(0.026)>3.92$.
\end{proof}

\begin{lemma}\label{le:word}
Let $f$ be holomorphic in $\D$, with a single simple zero at 0 and
$m\ge2$ occurrences of the value 1, all in $|z|\le r_*$. Then $m=2$, the outer
word of $1-f$ is conjugate to $A^2B$, and $f$ has a critical point
in $\D$. If both $1$-points coincide at $a$, then
$f=g\circ\omega$ for a holomorphic disk map $\omega$ fixing 0 with
$\omega(a)=s$.
\end{lemma}

\begin{proof}
For $1-f$ we have $n=1$ and at most $m$ nontrivial slits. The
table uses $D\ge D_m(r_*)$ for $m\le7$ and the round annulus
for $m\ge8$. Since $D\le W(T)$ and $W$ decreases, $D>W(T_0)$
excludes $T\ge T_0$. The last column also uses $T\ge4m-2$ and
$T\equiv\pm(2-4m)\bmod16$.
\begin{center}
\begin{tabular}{ccccc}
\toprule
$m$ & $D$ exceeds & $T_0$ & $W(T_0)$ is below & Possible $T$\\
\midrule
$2$ & $3.67$   & $18$ & $3.419$ & $6,10$\\
$3$ & $3.4419$ & $18$ & $3.419$ & $10$\\
$4$ & $3.326$  & $22$ & $3.196$ & $14,18$\\
$5$ & $3.257$  & $22$ & $3.196$ & $18$\\
$6$ & $3.210$  & $22$ & $3.196$ & none\\
$7$ & $3.177$  & $26$ & $3.031$ & none\\
$\ge8$ & $2.97$ & $30$ & $2.903$ & none\\
\bottomrule
\end{tabular}
\end{center}

\lead{Three or five occurrences.}
If $m=3$ or 5, the length is even since $\ell\equiv m+1\bmod2$.
The even-length estimate in~\eqref{eq:trace} forces $\ell=m+1$,
so the word is $A^mB=A^{m-1}\Pi$ in $\Gamma(2)$. Thus $p=m$, and \eqref{eq:flux} with $e=1$ gives
\[
 D\le W(10)-\frac{\arctan\kappa_{10}}{\kappa_{10}}<3.4415
 \quad(m=3),\qquad D<2.62\quad(m=5).
\]
For $m=3$ this contradicts $D>3.4419$. The narrow comparison uses
$0.72970<\kappa_{10}<0.72971$ (Appendix~\ref{app:separation}).

\lead{Four occurrences.}
Here $T=14$ or 18. At 18, the right side
of~\eqref{eq:mid} is below $0.056$ (use $v_0<0.19$), so $p\ge1$.
Equation~\eqref{eq:flux} with $e=4$ gives $D<3.18$.
At 14, $\ell=5$ or 7. Length seven has just one inverse, necessarily
$B^{-1}$, since a single $B$ would leave all $A$-letters in one run. The possible words are
\[
 A^iB^2A^{4-i}B^{-1}\quad(1\le i\le3),
 \qquad A^iBA^jBA^kB^{-1}\quad(i+j+k=4,\ i,j,k>0).
\]
Their absolute traces are $110,142,110$ and $50,82,50$ in the displayed
order of $i$ and lexicographic order of $(i,j,k)$. At length five the word $A^4B$ gives $p=4$, whence $D<2.92$.

\lead{Two occurrences.}
Here $T=6$ or 10, so $\ell\le5$. The only possible length-five word
$AB^2AB^{-1}$, obtained as in the four-occurrence case, has absolute
trace 38. Therefore $M=A^2B$ up to conjugation,
$p=2$, and the right side of~\eqref{eq:mid} is below $0.93$ since $v_0<0.16$. Lemma~\ref{le:mid} gives a critical point.

\lead{Lifting when the marks coalesce.}
Suppose both occurrences coincide at $a$. We check the two based loops
together, since individual free homotopy classes alone do not give a
lift. Choose positive peripheral generators around $a$ and 0 whose
product represents the outer loop. Their images under $1-f$ are, after
a common conjugation, $A^2$ and $UBU^{-1}$. Remove an initial power
of $A$ from $U$ by a common conjugation and a final power of $B$ by
cancellation. A nonempty remainder starts with $B^{\pm1}$ and ends
with $A^{\pm1}$. Then $A^2UBU^{-1}$ is cyclically reduced of length
greater than three, which is impossible. Thus the image subgroup is conjugate to $\langle A^2,B\rangle$. The covering criterion
lifts $1-f$ through $h$, and the bounded lift extends over both marks.
In the normalization~\eqref{eq:normalized} this gives the stated
factorization.
\end{proof}

\section{Why the two points must coincide}\label{sec:extremal}

Move the simple zero to 0 by a disk automorphism. Since $g$ gives
radius $s<r_*$, Lemma~\ref{le:word} reduces Theorem~\ref{th:center}
to minimizing $r=\max(|a|,|b|)$ for two $1$-points $a,b$. If
$a=b$, then $f=g\circ\omega$ and $\omega(a)=s$. Schwarz's lemma
gives $|a|\ge s$, with equality only for a rotation $\omega$.

The infimum $r_0$ is attained. On compact subsets of $r_0<|z|<1$
a minimizing sequence eventually omits $0,1,\infty$. Montel's
theorem gives a subsequence converging spherically there. The windings
on each surrounding circle are eventually 1 and 2. A finite constant
limit would force at least one winding to vanish, and a limit of
infinity would make them equal. The nonconstant limit omits all three
values by Hurwitz's theorem. Thus convergence is locally Euclidean and
extends through the enclosed disks by the maximum principle. The
argument principle preserves both counts, so in particular $r_0>0$.

Suppose $a\ne b$ at a minimum. Lemma~\ref{le:word} gives a critical
point. We show it is unique, then derive a contradiction from the
residues at the three marks.

\subsection{Varying the critical values}\label{sec:variation}
A pole of a vector field $V$ at a critical point can move its critical
value while keeping $f'V$ holomorphic. We use $f+t f'V$ near the
pole. Near the unit circle we need an exact change of variable, since
$f$ may be singular everywhere on the boundary.
\begin{lemma}\label{le:variation}
Suppose all three marks $0,a,b$ are simple. Let $P$ be a finite sum of
principal parts at critical points, with pole orders bounded by the
corresponding orders of $f'$. Put
\begin{equation}\label{eq:field}
 V(z)=P(z)-z^2\overline{P(1/\bar z)}-P(0)+\overline{P(0)}z^2.
\end{equation}
For small real $t$ there is a holomorphic competitor $f_t$ with its
simple zero at 0 and $1$-points $u-tV(u)+O(t^2)$, $u=a,b$.
On a fixed inner collar of the circle, $f_t=f\circ\chi_t$, where
$\chi_t$ preserves the circle and extends conformally across it with
$\chi_t=\mathrm{id}+tV+O(t^2)$ in $C^1$.
\end{lemma}
\begin{proof}
The field fixes 0 and is tangent to the circle.
Around each pole take two small concentric disks, the larger ones
disjoint and free of marks and all other critical points. The time-$t$
flow $\Phi_t$ is holomorphic and injective off the smaller disks for
small $|t|$ and preserves the unit circle. Form $G_t$ by patching
\[
 f\circ\Phi_t \quad\text{outside the larger disks},\qquad
 f+t f'V \quad\text{inside the smaller disks}.
\]
The poles cancel in the inner formula. On each transition annulus the
two expressions differ by $O(t^2)$ in $C^3$, by Taylor expansion of
the flow on a fixed compact neighborhood. Interpolate there with a
fixed smooth cutoff. Since $|f'|$ is bounded below on those annuli,
the Beltrami coefficient $\nu_t$ of $G_t$, taken to be zero elsewhere,
has $C^2$ norm $O(t^2)$.

Solve the Beltrami equation for $\psi_t:\D\to\D$ fixing 0 and the
boundary point 1. Then $f_t=G_t\circ\psi_t^{-1}$ is holomorphic~\cite{AB}.
To see that $\psi_t=\mathrm{id}+O(t^2)$ in $C^1$ on the closed disk,
reflect the coefficient by
$\nu_t(z)=\overline{\nu_t(1/\bar z)}\,z^2/\bar z^2$ for $|z|>1$.
It retains compact support away from 0 and the circle and has the
same order of smallness. For the Beurling transform $S$ solve
$\xi=\nu_t(1+S\xi)$ on the Sobolev space $H^2(\R^2)$. This is a
contraction since the multiplier of $S$ has modulus one and, by the
product rule, multiplication by $\nu_t$ has norm $O(t^2)$. The Cauchy transform of $\xi$ has
derivatives $\xi,S\xi$, so its $C^1$ norm is $O(t^2)$ by Sobolev
embedding and compact support of $\xi$. Adding the identity gives a
global diffeomorphism. Affine normalization to fix $0,1,\infty$
preserves this estimate locally, and uniqueness gives circle symmetry.

Uniform convergence keeps the larger disks free of marks. Elsewhere
the marks are precisely $\psi_t(\Phi_t^{-1}(u))$ for $u=0,a,b$,
giving the stated displacements. The collar map is
$\chi_t=\Phi_t\circ\psi_t^{-1}$.
\end{proof}

\subsection{Counting critical points}
Put $I=\{u\in\{a,b\}:|u|=r\}$. No field can move every point
of $I$ strictly inward, since inactive points stay inside by continuity.
The inward speeds divided by $r$ are $\Re(V(u)/u)$, $u\in I$.
Their vectors form a real subspace disjoint from the open positive orthant. By separation there are
nonnegative weights $\lambda_u$ of sum one such that
$\sum_{I}\lambda_u\Re(V(u)/u)=0$ for all fields.
Testing $P(z)=v/(z-c)$, $v\in\C$, and then higher poles at $c$, gives
\begin{equation}\label{eq:Q}
 Q(z)=\frac1z\sum_{u\in I}\lambda_u
       \left(\frac1{u-z}-\frac{\bar u}{1-\bar u z}\right),
 \qquad \ord_c Q\ge\ord_c f'\quad(f'(c)=0).
\end{equation}
For $P(z)=v/(z-c)$ and any $c$ off the marks,
\[
 V(z)=\frac{vz}{c(z-c)}-\frac{\bar v z^2}{\bar c(1-\bar c z)},\qquad
 \sum_{u\in I}\lambda_u\Re\frac{V(u)}u=\Re(vQ(c)).
\]
Differentiating $j-1$ times in $\Re c$ and dividing by $(j-1)!$
turns $P$ into $v/(z-c)^j$. Now apply stationarity at $c$ to obtain
$\Re(v Q^{(j-1)}(c))=0$ for every $v\in\C$ and
$1\le j\le\ord_c f'$.

To count the zeros of $Q$, put $G(z)=\sum_{u\in I}\lambda_u/(z-u)$. Then
$z^2Q=-zG(z)+r^2zG(r^2z)$. This is real and negative on the unit circle
and has negative real part for $r\le|z|<1$ away from poles, since
$\Re(w/(w-u))-1/2=(|w|^2-r^2)/(2|w-u|^2)$.

Thus $Q$ winds $-2$ times on the circle. It has at least one zero by
Lemma~\ref{le:word} and~\eqref{eq:Q}, and at
most three simple poles, at $0,a,b$. All three poles must occur, including the pole at 0.
Hence $|a|=|b|=r$, both weights are positive, and $f'$ has a single simple zero
$c$, with $0<|c|<r$.

\subsection{Three residues}\label{sec:three}
The logarithmic derivative $K=f'/[f(1-f)]$ of $f/(1-f)$ has the
same divisor as $Q$ in $\D$. Thus $J=K/Q$ has a holomorphic logarithm,
and residues determine $J$ at the marks. To estimate the logarithm,
write $U(z)=K(z)z(z-a)(z-b)/(z-c)$, also holomorphic and zero-free.
Put $P_u(z)=(z-u)(1-\bar u z)$. The function
$QzP_aP_b/P_c$ is holomorphic through the closed disk by the divisor
of $Q$, and real on its boundary since $P_u(z)=z|z-u|^2$ there.
It is therefore constant. Hence
\[
 J(z)=C U(z)\frac{(1-\bar a z)(1-\bar b z)}{1-\bar c z}.
\]
Put $\lambda=\lambda_a$.
The residues of $K$ at $0,a,b$ are $1,-1,-1$, respectively.
Taking the corresponding limits in $U$ and $J$ gives
\begin{equation}\label{eq:res}
 |U(0)|=r^2/|c|>r,\quad
 J(a)=a/\lambda,\quad J(b)=b/(1-\lambda),\quad
 \frac1{J(0)}=(1-r^2)\left(\frac{\lambda}a+\frac{1-\lambda}b\right).
\end{equation}

\lead{A uniform bound.}
We shall bound the nonlinear terms of $\log J$ independently of
$|a-b|$. First we prove $|K|<10^4$ on $|z|=R=0.8$. Lift $f$ on the universal cover of the annulus
$0.052<|z|<1$ to $\tau\in\HH$, normalizing at the point in
question by $\gamma\in\mathrm{PSL}_2(\mathbb Z)$ so $Y=\Im\tau\ge\sqrt3/2$.
The projection becomes $\Lambda\circ\gamma^{-1}$. Its deck group remains
$\Gamma(2)$ by normality.
Set $\alpha=\pi/\log(1/0.052)$ and $\eta=\alpha\log(1/R)$.
Annular Schwarz--Pick, on a tangent and on a single turn with monodromy
$M'$, gives
\[
  \frac{|\tau'|}Y\le\frac{\alpha}{R\sin\eta}<7,\qquad
  \sinh\big(d_{\HH}(\tau,M'\tau)/2\big)
       \le\frac{\sinh(\pi\alpha)}{\sin\eta}<70 .
\]
Here $e^{i\alpha v}$, $v=\log(z/0.052)$, maps a pair of points one
turn apart to a ray of angle $\pi-\eta$ with ratio $e^{-2\pi\alpha}$.
This gives the second bound. As $M'\in\Gamma(2)$ is hyperbolic, its
fixed points $x_1,x_2$ are real and its lower-left entry has modulus
at least two. The displacement on the left is therefore
$|c_{M'}||\tau-x_1||\tau-x_2|/(2Y)\ge Y$.

The period 2 of $\Lambda\circ\gamma^{-1}$ gives a single-valued
function $H$ of $q=e^{\pi i\tau}$ with $H(q)=f/(1-f)$ along the
lift. It is univalent on $0<|q|<e^{-\pi/2}$, since each
nontranslation in $\Gamma(2)$ sends a point of height $Y>1/2$ to
height at most $1/(4Y)<1/2$. At the test point $2|q|<e^{-\pi/2}$.
The open disk $B(q,|q|)$ thus lies in this punctured disk, where $H$
omits 0 and $\infty$. Koebe's quarter
theorem gives $|qH'(q)|/4\le |H(q)|$. As $K=\pi i\tau' qH'(q)/H(q)$,
we obtain $|K|\le4\pi\cdot7\cdot70<10^4$.

In particular $|U|<10^4$ on this circle since
$(R+0.052)^3/(R-0.052)<1$. For $L=\log J=\sum L_k z^k$,
Carath\'eodory's coefficient bound applied to $\log(10^4/U)$,
together with $|U(0)|>r$ and the three reflected factors, gives
\[
 |L_k|\le2R^{-k}\log(10^4/r)+3r^k/k\quad(k\ge1).
\]
Summing with weights $r^k$ gives $|L(z)-L(0)|<2$ on $|z|\le r$.
We will use the stronger estimate for the nonlinear terms
\begin{equation}\label{eq:small}
 \sum_{k\ge2}(k-1)|L_k|r^k
 \le 2\left(\frac r{R-r}\right)^2\log(10^4/r)
        +\frac{3r^4}{(1-r^2)^2}<0.13.
\end{equation}
Both upper bounds increase up to $r=0.052$.
The coefficient $L_1$ need not be small. The fixed zero lets us
eliminate it.

\subsection{An interpolation contradiction}
Rotate and order the points so $a=re^{i\theta}$ and $b=re^{-i\theta}$,
$0<\theta\le\pi/2$. Interpolate $L$ linearly at $a,b$ and evaluate
at 0. The error is
\[
 E=\frac{aL(b)-bL(a)}{a-b}-L(0).
\]
The coefficient multiplying $L_k r^k$ for $k\ge2$ is
$-\sin((k-1)\theta)/\sin\theta$. Thus $|E|<0.13$ by \eqref{eq:small},
uniformly even when $a,b$ are very close.

Now set $x=\tfrac12\log((1-\lambda)/\lambda)$ and
$B_0=2(1-r^2)\cos(\theta-ix)$. Equation~\eqref{eq:res}
gives $J(a)/J(0)=B_0e^{x+i\theta}$ and $J(b)/J(0)=B_0e^{-x-i\theta}$.
Since $\phi=\arg B_0$ lies in $[-\pi/2,\pi/2]$ and the two logarithmic
increments have modulus less than 2, neither argument $\phi\pm\theta$
can differ from the corresponding imaginary increment by a nonzero
multiple of $2\pi$. Thus
\[
                 E=\Log B_0-\theta\cot\theta+i x\cot\theta.
\]
At $\theta=\pi/2$ we would have $|\Im E|=|\phi|=\pi/2$.
Otherwise $\tan\phi=\tan\theta\tanh x$, so $\phi$ and $x$ have the
same sign and $|\phi|+|x|\cot\theta=|\Im E|<0.13$. By convexity,
\[
 \log\cosh x-\log\cos\phi
 \le x\tanh x+\phi\tan\phi
 =(|x|\cot\theta+|\phi|)\tan|\phi|<0.02.
\]
But $\theta\cot\theta-\log(2\cos\theta)$ is increasing from $1-\log 2$,
since its derivative is $(\tan\theta-\theta)/\sin^2\theta$. Thus
\[
 \Re E=\log(2(1-r^2)\cos\theta)-\theta\cot\theta+
            \log\cosh x-\log\cos\phi<-0.28,
\]
contrary to $|E|<0.13$. This proves Theorem~\ref{th:center}.\hfill$\square$

\begin{proof}[Proof of Theorem~\ref{th:gold}]
Let $\rho=\rho(f)\le\mu<0.026$. By Lemma~\ref{le:general}, after
exchanging the values if necessary, $f$ has a unique zero $z_0$ and
it is simple. Every $1$-point $a$ satisfies
\[
                  \sigma(z_0,a)\le\frac{2\rho}{1+\rho^2}\le s .
\]
By Theorem~\ref{th:center} both bounds are attained and there is just
one $1$-point, of order two. Equality in the hyperbolic triangle
inequality through 0 puts the marks at antipodal points of modulus
$\mu$. The automorphism $T$ fixes their midpoint 0, so it is a rotation.
Conversely, $\rho(h)=\mu$.
\end{proof}

\lead{Distinct conjugate points.}
On $(0,s)$ the real function $g$ is less than 1, so $g''(s)<0$.
For $s<t<1$, the function $g(tz)/(1+\eta)$ has a simple zero at 0
and exactly two distinct conjugate $1$-points for small $\eta>0$.
The local quadratic expansion splits the double point into a
nonreal pair, and Rouch\'e's theorem on $|z|=1$ preserves the count.
Taking $\eta\downarrow0$ and then $t\uparrow1$ gives the infimum $s$.
By compactness and Theorem~\ref{th:center}, the pair must coalesce in
any minimizing sequence. Opposite points cannot coalesce at positive
radius, so their infimum is strictly larger.

\section{Stability at the double point}\label{sec:stability}

To recover the lift through $g$ we merge the two $1$-points. We
must control both the valence, for the area argument below, and the
change of variable near the circle, for \S\ref{sec:lower}.

\begin{prop}\label{pr:stability}
Let $f$ be holomorphic in $\D$, with just one zero, simple and at 0,
and two $1$-points $a,b$ counted with multiplicity. Put
\[
 x_0=\frac{a+b}2,\qquad \eta=\frac{a-b}2,\qquad
 r=\max(|a|,|b|),\qquad \epsilon=r-s .
\]
There is an absolute $\epsilon_0>0$ such that for
$\epsilon\le\epsilon_0$ one can rotate the variable so $x_0>0$. Then
\begin{equation}\label{eq:stability}
 |\eta|^2=O(\epsilon),\qquad
 \max_{|z|\le R}|f(z)-g(z)|=O_R(\epsilon)\quad(0<R<1).
\end{equation}
The separation exponent $1/2$ is sharp. Moreover, there
is a holomorphic $F=g\circ\omega$ with $\omega:\D\to\D$, $\omega(0)=0$,
such that
\begin{equation}\label{eq:defect}
 1-|\omega'(0)|=O(\epsilon),\qquad F=f\circ\chi
 \quad\text{on a fixed collar inside $\partial\D$}.
\end{equation}
Here $\chi$ is conformal across the circle, maps it onto itself and is
$\mathrm{id}+O(\epsilon)$ in $C^1$ on the collar. If $f$ has valence
at most $d$, then $F$ has valence at most $d+2$. The threshold for
$\epsilon$, the collar and the implied constants are independent of $f$.
\end{prop}

\begin{proof}
By compactness and Theorem~\ref{th:center}, we can rotate so $x_0>0$,
$a,b\to s$ and $f\to g$ locally uniformly as $\epsilon\to0$.
Merging the points will save at least $c_0|\eta|^2$ in radius. The
delicate case is tangential motion, when neither modulus changes to
first order.

\lead{Merging the marks.}
Choose three fixed concentric disks $E_0\Subset E_1\Subset E$ about $s$
so small that $g$ has a quadratic coordinate on a neighborhood of
$\bar E$, and $0\notin\bar E$. In $E$ write
$f-1=H(z)((z-x_0)^2-\eta^2)$.
By division on a surrounding circle, $H$ converges locally with all derivatives to
$H_*(z)=(g(z)-1)/(z-s)^2$, which is nonzero there. Writing $\beta=H'(x_0)/H(x_0)$, the only nearby critical
point is $c=x_0+\tfrac12 \beta \eta^2+O(|\eta|^4)$.

Use the field $V_u$ of~\eqref{eq:field} with $P(z)=u/(z-c)$,
$u\in\C$ small. As in \S\ref{sec:variation}, interpolate between
$f+f'V_u$ on $E_0$ and $f\circ\Theta_u$ outside $E_1$, where
$\Theta_u$ is the time-one flow.
The pole cancels and the shift of the critical point contributes
only at second order, so the new critical value is $f(c)+f''(c)u+O(|u|^2)$.
Since $f(c)-1=-H(x_0)\eta^2+O(|\eta|^4)$ and $f''(c)=2H(x_0)+O(|\eta|^2)$,
the real implicit function theorem makes this value 1 with
$u=\eta^2/2+O(|\eta|^4)$.

Rouch\'e's theorem on $\partial E_0$ preserves both counts.
On the transition annulus, $C^1$ convergence to $g$ excludes marks
and critical points. Outside $E_1$ the flow is injective and misses
the original pair, leaving just the simple zero at 0.

Let $\Psi_u$ be the straightening map fixing 0 and 1. The estimate
of \S\ref{sec:variation} gives $\Psi_u=\mathrm{id}+O(|u|^2)$ in $C^1$,
uniformly since the transition annulus is fixed. Write $F$ for the
straightened function and $a_*$ for its double $1$-point.
The regular part of $V_u$ at $c$ is
$v_0=u/c-\bar u c^2/(\bar c(1-|c|^2))$.
At $c$ we have $(f'V_u)'=f''v_0+uf'''/2$.
The critical point thus moves by
$-v_0-u f'''(c)/(2f''(c))+O(|u|^2)$, including the straightening error.
Since $f'''(c)/f''(c)=3\beta+O(|\eta|^2)$,
\begin{equation}\label{eq:collapse}
 a_*=x_0-\left(\frac \beta4+\frac1{2x_0}\right)\eta^2+
       \frac{x_0}{2(1-x_0^2)}\bar \eta^{\,2}+O(|\eta|^4).
\end{equation}
All remainders are uniform by convergence on the fixed disks and the
nonvanishing of the limiting second derivative at $s$. If $\eta=0$ take
$F=f$.

\lead{The sign at the double point.}
For the centered cover put
\[
 U_*(z)=\frac{z(z-s)g'(z)}{g(z)(1-g(z))}
 =-\frac z{g(z)}\left(2+(z-s)\frac{H_*'(z)}{H_*(z)}\right).
\]
The second identity holds near $s$ since $g-1=(z-s)^2H_*$.
Thus $U_*$ is holomorphic without zeros in $\D$, with
$U_*(0)=-s$ and $U_*(s)=-2s$.
As in \S\ref{sec:three}, $|U_*|<10^4$ on $|z|=0.8$.
Write $L_*=\log U_*$. Cancel the linear term as
in~\eqref{eq:small}, now without the reflected factors, to obtain
\[
 |sL_*'(s)-L_*(s)+L_*(0)|
 \le 2\left(\frac{s}{0.8-s}\right)^2\log\frac{10^4}{s}<0.13 .
\]
In particular $s\Re L_*'(s)\le\log 2+0.13<1$.
Expanding at $s$ gives
\[
  \Re\frac{H_*'(s)}{H_*(s)}
   =2\Re\left(\frac{U_*'(s)}{U_*(s)}-\frac1s\right)<0.
\]
For $\eta=x+iy$ we have $r=x_0+|x|+y^2/(2x_0)+O(|\eta|^3)$.
Subtracting $|a_*|$ in~\eqref{eq:collapse} cancels the
$y^2/(2x_0)$ term, giving
\[
 r-|a_*|= |x|+\left(-\tfrac14\Re \beta+\frac{x_0}{2(1-x_0^2)}\right)y^2
      +O(x^2+|xy|+|\eta|^3)\ge c_0|\eta|^2
\]
for some $c_0>0$. The coefficient of $y^2$ stays positive and
the error is $o(|x|+y^2)$. Since $|a_*|\ge s$ by Theorem~\ref{th:center},
the first bound in
\eqref{eq:stability} follows.

\lead{Sharpness.}
To split the double point, repeat the construction on $E_0,E_1$
with $f=g$ and $c=s$. Instead of prescribing the critical value,
take $u=t^2/2$ for small real $t>0$. On $E_0$ we have
\[
 \frac{(g+g'V_u)(s+t\zeta)-1}{t^2g''(s)/2}=\zeta^2+1+O(t)
\]
for bounded $\zeta$. As before, the transition annulus stays free of
marks and the outer flow preserves the simple zero at 0. Straightening
moves the two roots by $O(t^4)$. The resulting pair $s\pm it+O(t^2)$
has radius excess $O(t^2)$, proving sharpness.

\lead{The lift.}
On compact sets $F-f=O_R(|\eta|^2)$ by the construction.
Since $|a_*|\ge s$, $x_0\le r$ and $a_*=x_0+O(|\eta|^2)$, we have
$a_*=s+O(\epsilon)$.
Now $|a_*|<r_*$, so Lemma~\ref{le:word} gives $F=g\circ\omega$ with
$\omega(0)=0$ and $\omega(a_*)=s$. Thus $\omega(z)/z$ has modulus
at most one and equals $s/a_*=1+O(\epsilon)$ at $a_*$. Schwarz--Pick
gives the same estimate on compact sets, since a disk of fixed
pseudohyperbolic radius about $s/a_*$ has Euclidean radius
$O(1-|s/a_*|^2)$. The constant case is immediate. This proves~\eqref{eq:stability} and the derivative
bound in~\eqref{eq:defect}.

Off $\Psi_u(E_1)$ we have $F=f\circ\chi$ with
$\chi=\Theta_u\circ\Psi_u^{-1}$ injective. On a fixed collar it is
conformal across the circle and differs from the identity by
$O(|u|)=O(\epsilon)$ in $C^1$, proving~\eqref{eq:defect}.

If $f$ has valence at most $d$, so does $F$ off $\Psi_u(E_1)$.
On $E\supset\Psi_u(E_1)$, write $F=1+\chi_0^2$ with
$\chi_0=(z-a_*)\sqrt{(F-1)/(z-a_*)^2}$. For $E$ small, $\chi_0'$
stays in a disk missing 0. Integration along segments gives injectivity,
so the exceptional set adds at most two preimages.
\end{proof}

\subsection{A lower bound from area}\label{sec:area}
For a near minimizer $f_0\in\mathcal F_2$ put
$\delta=\rho(f_0)-\mu$. For small $\delta$, Lemma~\ref{le:general} gives a
single simple mark over one of the values, and after exchange and
moving this mark to 0 the other marks obey
\[
       s\le r\le\frac{2\rho(f_0)}{1+\rho(f_0)^2}=s+O(\delta).
\]
Since $s<r_*$, Lemma~\ref{le:word} excludes higher totals.
Proposition~\ref{pr:stability} applies with $\epsilon=O(\delta)$. These normalizations preserve valence.

Set $\alpha=|\omega'(0)|$. If $f_0$ has valence at most $d$, the area
formula and $\operatorname{area}(X)=2\pi$ give
\begin{align*}
  2\pi(d+2)
  &\ge\int_{\D}\lambda_X(F)^2|F'|^2\,\dd A
   \ge\int_{\D}\frac{4|\omega'|^2}{(1-|\omega|^2)^2}\,\dd A\\
  &=4\sum_{k\ge1}\frac1k\int_{\D}|(\omega^k)'|^2\,\dd A
    \ \ge\ 4\pi\sum_{k\ge1}\alpha^{2k}
    =\frac{4\pi\alpha^2}{1-\alpha^2}.
\end{align*}
The second inequality holds because $g$ pulls the target metric back
to the hyperbolic metric of the punctured disk, which dominates the disk
metric. The last keeps only the coefficient of $z^k$ in $\omega^k$.
Thus $1-\alpha\ge1/(d+4)$, so~\eqref{eq:defect} gives $V_d-\mu\gtrsim1/d$.

\section{Rational approximation by reflection}\label{sec:rational}

We construct Belyi maps of degree $O(M^2)$ with two marks of moduli
$\mu+O(M^{-2})$. Eremenko~\cite[Theorem~2 and \S5]{E26} used finite
subtrees of the tree dual to the Farey tessellation to approximate
certain real meromorphic functions. Our choice of subtree comes from
the Green function. A cut of diameter $r$ next to the circle costs
$O(r^2)$ at a fixed interior point, so we split the intervals that give the largest decrease in the sum
of squared lengths.

\subsection{The covering polygon}\label{sec:polygon}
Let $\pi_0:\HH\to\D\setminus\{-\mu,\mu\}$ be the quotient by
$\langle A^2,B\rangle$ with $h\circ\pi_0=\Lambda$.
Its fundamental polygon~\cite[\S7]{BE} consists of the
four ideal triangles
$(j,j+1,\infty)$ for $-2\le j\le1$, and the two half-disks on
$[-2,-1]$ and $[1,2]$. Pairing the vertical sides by $A^2$ and the
circular sides by $B$ joins the two intervals into a circle.

The right half of the polygon maps onto the upper half-disk
(Appendix~\ref{app:separation}), so $\pi_0$ extends conformally
across $(1,2)$ by reflection. At 1 and 2 the geodesic side meets
the real line at right angles, as do the diameter and the semicircle
in the image. Reflecting first across the geodesic gives a
half-neighborhood. Reflection across the real line now extends
$\pi_0$ and its inverse there. The other interval follows by symmetry.

\subsection{Choosing the triangles}
A frontier interval has Farey neighbors $a/b<c/e$ as endpoints,
$bc-ae=1$. Inserting the mediant $(a+c)/(b+e)$ adds one ideal triangle
and leaves two smaller intervals. Its gain in squared length is
\[
 \frac1{b^2e^2}-\frac1{b^2(b+e)^2}-\frac1{e^2(b+e)^2}
       =\frac{2}{be(b+e)^2}.
\]
For $M>1$ split exactly when $be(b+e)^2\le M^4$. The product $be(b+e)^2$
increases along every branch, so every eligible split is reached
(Figure~\ref{fig:farey}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[line cap=round, line join=round,
                    front/.style={draw=jade,line width=1pt},
                    old/.style={draw=ink!62,line width=.5pt}]
% The point p/q has horizontal coordinate 5.4(p/q-1).
\foreach \shift/\stage in {0/1,7.05/5}{
 \begin{scope}[xshift=\shift cm]
  \fill[ink!8] (0,0) arc (180:0:2.7) -- cycle;
  \ifnum\stage=1
    \def\frontier{1/1/3/2,3/2/2/1}
    \def\ticks{1/1,3/2,2/1}
    \node[ink] at (2.7,1.86) {\small one split};
  \else
    \def\frontier{1/1/5/4,5/4/4/3,4/3/3/2,3/2/5/3,5/3/7/4,7/4/2/1}
    \def\ticks{1/1,5/4,4/3,3/2,5/3,7/4,2/1}
    \node[ink] at (2.7,1.86) {\small five splits};
    \draw[old] (0,0) arc (180:0:1.35) arc (180:0:1.35);
    \draw[old] (0,0) arc (180:0:.9) (3.6,0) arc (180:0:.9);
  \fi
  \foreach \p/\q/\r/\s in \frontier {
    \pgfmathsetmacro{\rad}{2.7/(\q*\s)}
    \filldraw[fill=white,front] ({5.4*(\p/\q-1)},0)
       arc[start angle=180,end angle=0,radius=\rad cm];
  }
  \draw[ink,line width=.8pt] (0,0) arc (180:0:2.7);
  \draw[ink!65,thin] (-.10,0)--(5.5,0);
  \foreach \p/\q in \ticks {
    \fill[ink] ({5.4*(\p/\q-1)},0) circle (.8pt);
    \node[anchor=base,inner sep=0pt] at ({5.4*(\p/\q-1)},-.47)
      {$\ifnum\q=1 \p\else\frac{\p}{\q}\fi$};
  }
 \end{scope}
}
\end{tikzpicture}
\caption{Added triangles over $[1,2]$ for $4\le M^4<18$ and
$48\le M^4<100$. The white half-disks are omitted. At $M^4=100$
each end interval splits, saving $1/50$ against $1/75$ for $[4/3,3/2]$.}
\label{fig:farey}
\end{figure}

A denominator pair $(b,e)$ occurs at most once per tree. Subtracting
the smaller entry from the larger recovers the parent. For $b\le e$,
a split requires $b\le M$ and $e\le (M^4/b)^{1/3}$. Summing and using
symmetry gives $O(M^2)$ splits.
The squared frontier lengths sum to the gain from all remaining splits. Indeed the longest interval after $k$ full levels is at
most $1/(k+1)$, while the sum of lengths is one. Using
$be^3\le be(b+e)^2\le4be^3$, the remaining sum is bounded by summing $2/(be^3)$
over $e\ge b$ with $e>(M^4/(4b))^{1/3}$. This gives at most
\[
 C\sum_{b\le M}M^{-8/3}b^{-1/3}
       + C\sum_{b>M} b^{-3}=O(M^{-2}).
\]
Every remaining length is $O(M^{-4/3})$ since
$M^4<be(b+e)^2\le4(be)^3$.

\subsection{Reflection and degree}
The initial four triangles, paired and with the two interior cusps filled,
form a disk with two frontier edges. Each split attaches a triangle along
one edge and adds one distinct boundary vertex. Thus the retained region
$\Omega_M\subset\D$ is a Jordan domain whose finitely many vertices lie
on $\partial\D$. Each omitted half-disk over an interval $I$ projects into
a ball $B(\xi_I,r_I)$ with $|\xi_I|=1$ and $r_I\le C|I|$, by the analytic
boundary charts. In particular every fixed compact subset of $\D$ is
eventually retained.

Choose a Riemann map $\psi_M:\D\to\Omega_M$ fixing 0 with positive
derivative. It extends homeomorphically to the boundary. Along every open
frontier edge, $h$ takes real values, since the edge is a modular translate
of a side of the basic ideal triangle. At a vertex, a modular transformation
sending it to infinity puts all incident triangles in a strip of finite
horizontal width near that cusp. In this coordinate $h$ is $\Lambda(\tau)=16q+O(q^2)$,
$q=e^{\pi i\tau}$, followed by a M\"obius permutation of
$\{0,1,\infty\}$~\cite[(23.17.4), (23.18.1)--(23.18.2)]{DLMF}.
Thus $h$ has a single spherical limit along the entire fan.
By Schwarz reflection $h\circ\psi_M$ extends across the open edges,
with the same limit on both sides at each vertex. This gives a rational
map with no pole in $\D$. The open edges are analytic, so $\psi_M$
extends conformally across their preimages. Hence branching occurs
only over $0,1,\infty$.

Since $\Lambda$ maps the triangle $(0,1,\infty)$ conformally onto
a half-plane and modular transformations permute the three cusp
values, each retained triangle and its reflection map onto opposite
half-planes. Each pair covers a nonreal value once. The degree is
the number of retained triangles, $O(M^2)$.

\lead{Motion of the marks.}
Write $G_U(z)=-\log|\psi_U^{-1}(z)|$ for the Green function of a
simply connected domain $U$ with pole at 0, where $\psi_U$ is the
normalized Riemann map from $\D$. On each frontier edge,
for large $M$,
\[
 -\log|z|\le C(1-|z|^2)
 \le C r_I^2\frac{1-|z|^2}{|z-\xi_I|^2}.
\]
The first estimate uses only the boundary collar containing all
edges for large $M$. The difference $G_\D-G_{\Omega_M}$ is harmonic
even at 0, with removable value $-\log\psi_M'(0)$, and nonnegative by
domain monotonicity. At a vertex both Green functions tend to zero.
The sum of the Poisson kernels on the right, with weights $Cr_I^2$,
therefore majorizes this difference by the maximum principle.
The kernels are uniformly bounded on any compact $K\subset\D$, giving
\begin{equation}\label{eq:green}
 0\le G_\D-G_{\Omega_M}\le C_K\sum_I r_I^2=O_K(M^{-2})\quad\text{on }K.
\end{equation} Evaluating at
$\pm\mu$ places both marks of $h\circ\psi_M$ at modulus
$\mu+O(M^{-2})$. Taking $M$ a sufficiently small constant times $\sqrt d$
proves the upper bound for $R_d$, and hence for $V_d$. If poles on the circle are also forbidden, replacing $z$ by
$(1-d^{-2})z$ moves them outside without changing the order.

\section{The polynomial lower bound}\label{sec:lower}

A polynomial cannot put a pole at a boundary cusp. We measure the
resulting loss by its logarithmic derivative. A cusp of denominator $q$
forces a change on scale $1/(q\sqrt d)$ near the boundary. In a range
$Q\le q<2Q$ there are of order $Q^2$ such cusps. The squares of their
scales therefore add up to order $1/d$ in each range.

\subsection{Boundary coordinates}\label{sec:charts}
By \S\ref{sec:polygon}, $\pi_0$ is locally conformal across the
closed base intervals. Cover them by finitely many subintervals
on whose slight enlargements $\pi_0$ is still injective. In the
resulting collar charts, $\pi_0$ and its inverse $\tau$ are uniformly
bi-Lipschitz with bounded second derivatives. The same holds after the
fixed change of variable in~\eqref{eq:normalized}. Thus $h=\Lambda\circ\tau$
or $g=1-\Lambda\circ\tau$, and $\delta_z=1-|z|\asymp\Im\tau(z)$.
Write $\xi_{p/q}=e^{i\theta_{p/q}}$ for the boundary point corresponding
to a reduced rational $p/q$ in a chart. There are $O(q)$ such points
for each $q$. All constants are independent of the cusp and of $d$.

\lead{Height.}
For $H=h$ or $g$ and $z=|z|e^{i\theta}$ in the collar,
\begin{equation}\label{eq:height}
 \log^+\max\left\{|H(z)|,\frac1{|H(z)|},\frac1{|H(z)-1|}\right\}
 \lesssim 1+
 \sup_{p/q}\frac{\delta_z}{q^2(\delta_z^2+
                         \operatorname{dist}(\theta,\theta_{p/q})^2)} .
\end{equation}
The supremum runs over the enlarged charts, and
$\operatorname{dist}$ denotes angular distance. Take $z$ in a smaller
chart and move $\tau(z)$ to a standard modular fundamental region.
The new height $Y$ is either $\Im\tau$ or $\Im\tau/|q\tau-p|^2$
for a primitive bottom row $(q,-p)$. Outside the enlarged interval,
$|\tau-p/q|$ is bounded below. Inside,
\[
 |\tau-p/q|^2\asymp |z-\xi_{p/q}|^2
 \asymp\delta_z^2+\operatorname{dist}(\theta,\theta_{p/q})^2.
\]
The left side of~\eqref{eq:height} is $O(1+Y)$. This follows by
compactness for bounded $Y$, and for large $Y$ from the expansion in
\S\ref{sec:rational}, since modular transformations only permute
$0,1,\infty$~\cite[\S\S23.17--23.18]{DLMF}.

\lead{Growth below a pole cusp.}
Take a closed interval of positive length in one chart inside $(1,2)$
and restrict to $p,q$ odd. These
rationals represent the cusp with value infinity. With $\xi=\xi_{p/q}$
and $w=(1-t)\xi$, as $q^2t\to0$,
\begin{equation}\label{eq:radial}
 \frac{w g'(w)}{g(w)}
    =\frac{\pi}{\ell_\xi q^2t^2}\left(1+O(t)+O(e^{-c/(q^2t)})\right),\qquad \ell_\xi\asymp1 .
\end{equation}
Conformality at the boundary gives
$\tau(w)=p/q+i \ell_\xi t+O(t^2)$ with $\ell_\xi=|\tau'(\xi)|\asymp1$.
A modular map with bottom row $(q,-p)$ gives the coordinate
$\tau_1=\mathrm{const}-1/(q^2(\tau-p/q))$. Hence
\[
 \Im\tau_1\asymp(q^2t)^{-1},\qquad
 \frac{\dd\tau_1}{\dd t}=\frac{-i}{\ell_\xi q^2t^2}(1+O(t)).
\]
Apply $w\partial_w=-(1-t)\partial_t$ to the logarithm of
$g=C_\xi e^{-\pi i\tau_1}(1+O(e^{-\pi\Im\tau_1}))$ to get~\eqref{eq:radial}.
The differentiated series is uniform over the finitely many target permutations.

\subsection{A cost at each pole cusp}\label{sec:cost}
Let $P$ be a polynomial in $\mathcal F_2$ of degree at most $d$, with
$\delta=\rho(P)-\mu\le(\log d)/d$. Larger defects already suffice.
Replace $P$ by $1-P$ if necessary to put the simple mark over 0.
A disk automorphism need not preserve polynomiality. We therefore
keep $P$ in its original coordinate and absorb the automorphism
of \S\ref{sec:stability} into the collar map, giving
\[
 g\circ\omega=P\circ\chi\quad\text{on a fixed outer collar},
 \qquad \omega(0)=0,\quad 1-|\omega'(0)|\lesssim\delta .
\]
Here $\chi$ maps the circle to itself, extends across it, and
differs in $C^1$ by $O(\delta)$ from a disk automorphism
in a compact family, since the initial simple mark lies in a fixed
compact set. Rotate the source again to have $\omega'(0)>0$.
On the circle write $\chi(e^{ix})=e^{i\beta(x)}$.
The compact family gives $\beta'\asymp1$. For $z=(1-t)e^{ix}$,
as $d\to\infty$ and $t\to0$, the $C^1$ estimate gives uniformly
\[
       1-|\chi(z)|\asymp t,\qquad
       \frac{\chi(z)}{z\chi'(z)}=\frac1{\beta'(x)}+o(1).
\]

For $1/2<|w|<1$ the root factorization of $P$ gives
\begin{equation}\label{eq:poly}
 \Re\frac{wP'(w)}{P(w)}\le d/2+O(1).
\end{equation}
For $|a|\ge1$ each root contributes $\Re(w/(w-a))\le1/2$.
The only interior root is simple with $|a|<0.026$.

To add the losses at the cusps, write
$\psi=\omega/z$ and $b=(1-\psi)/(1+\psi)$. Then $\Re b\ge0$
and $b(0)=O(\delta)$ is real. Thus in the Herglotz representation
\[
 b(z)=\int\frac{e^{ix}+z}{e^{ix}-z}\,\dd\nu(x)
\]
the positive measure $\nu$ has mass $b(0)$. Hence
$|b(z)|\lesssim\delta/(1-|z|)$.

Take the pole cusps of \S\ref{sec:charts} with $q_j\le Q=d^{1/8}$ and set
$t_j=A/(q_j\sqrt d)$ for a small fixed $A>0$.
For $|z|=1-t_j$,
\[
 |\omega(z)/z-1|\lesssim\delta/t_j\lesssim
 A^{-1}Q\log d/\sqrt d=o(Q^{-2}).
\]
We need the \emph{image} point directly below the cusp, since the
phase in~\eqref{eq:radial} matters. The last estimate gives winding one on
each of these circles. Choose $z_j=(1-t_j)e^{i\alpha_j}$ so that
$\omega(z_j)$ lies on the radius ending at $\xi_j$. The angles
$\alpha_j$ are still separated by $\gtrsim Q^{-2}$, by the separation
of reduced fractions in the fixed chart.

We claim that for a sufficiently small absolute $c>0$,
\begin{equation}\label{eq:mass}
                        \Re b(z_j)\ge c t_j .
\end{equation}
Otherwise $|b'(z_j)|\le2\Re b(z_j)/(1-|z_j|^2)=O(c)$ and
$1-|\psi|^2=4\Re b/|1+b|^2$ give
\[
 1-|\omega(z_j)|=(1+O(c))t_j,\qquad
 z_j\omega'(z_j)/\omega(z_j)=1+O(c).
\]
Since $q_j^2t_j=o(1)$, the chain rule, \eqref{eq:radial} and the positive
factor above give, at $z=z_j$,
\[
 \Re\frac{\chi(z)P'(\chi(z))}{P(\chi(z))}
 =\Re\left(\frac{\chi(z)}{z\chi'(z)}
 \frac{z\omega'(z)}{\omega(z)}
 \frac{\omega(z)g'(\omega(z))}{g(\omega(z))}\right)\ge c_1 d/A^2.
\]
Here $1/2<|\chi(z_j)|<1$ uniformly for large $d$. Choosing $c$ and then $A$ small contradicts \eqref{eq:poly}.

\lead{Adding the losses.}
Multiply the Poisson formula for $\Re b(z_j)$ by $t_j$ and
sum~\eqref{eq:mass} to get
\[
 \sum_j t_j^2\lesssim\int\sum_j
 \frac{t_j^2}{t_j^2+\operatorname{dist}(x,\alpha_j)^2}\,\dd\nu(x)
 \lesssim \delta .
\]
The closest term is at most one. Since $t_j^2\lesssim1/d$ and the angles
are separated by $\gtrsim Q^{-2}$, the other terms sum to
$O(Q^4/d)\sum_{\ell\ge1}\ell^{-2}$.

In each large dyadic range $T\le q<2T$ with $2T\le Q$ there are $\gtrsim T^2$ reduced
odd pairs in our fixed interval. This follows by M\"obius inversion over
odd common divisors, with positive density
$\tfrac14\prod_{\ell\ \text{odd prime}}(1-\ell^{-2})$ and error
$O(T\log T)$. Thus $\delta\gtrsim\sum_j t_j^2\gtrsim(\log Q)/d\asymp(\log d)/d$.

\section{Polynomial approximation at the same scales}\label{sec:upper}

Moving the whole circle inward by $1/\sqrt n$ costs too much.
Near a cusp of denominator $q$ we use depth $1/(q\sqrt n)$ over an
arc of comparable length. The mean depth controls how far the marks
move. The local depth controls the growth of $h$ and the room for
analytic continuation. We place interpolation nodes to offset that growth.

\subsection{The depth of the boundary}
Index the rationals in the enlarged charts of \S\ref{sec:charts} by
$j$, writing $q_j$ for the denominator and $\theta_j$ for the boundary
angle. For $q_j\le Q_n=\sqrt n/\log n$ put $a_j=1/(q_j\sqrt n)$ and
define
\[
 w(x)=\max\left\{\frac{\log n}{n},\
   \max_j\frac{a_j^3}{a_j^2+\operatorname{dist}(x,\theta_j)^2}\right\}.
\]
Each peak has height and width comparable to $a_j$
(Figure~\ref{fig:profile}). The cutoff
omits only terms whose peak falls below $(\log n)/n$.
The function $w$ is uniformly Lipschitz and its mean is
$O((\log n)/n+\sum_j a_j^2)=O((\log n)/n)$
since there are $O(q)$ indices with $q_j=q$. For the Poisson and singular integrals below we need sublinear
growth. With $\beta=2/3$ we have
\begin{equation}\label{eq:growth}
 |w(x+t)-w(x)|\le C w(x)^{1-\beta}|t|^\beta,\qquad |t|\le\pi .
\end{equation}
For $|t|\le w(x)$ use the Lipschitz bound. Otherwise consider the maximizing
term at $x+t$. If its center is farther than $2|t|$ from $x$, its value
there is $O(w(x))$. For a closer center, $a_j^3\le w(x)(a_j^2+4t^2)$
gives the required estimate.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[line cap=round,line join=round,font=\small]
% Chart model. Horizontal scale 9.6 cm, vertical scale 134.4 cm.
\pgfmathsetmacro{\floorline}{134.4*ln(4096)/4096}
\fill[jade!12] (0,0) rectangle (9.6,\floorline);
\draw[jade,line width=.65pt] (0,\floorline)--(9.6,\floorline);
\begin{scope}
 \clip (0,-.01) rectangle (9.6,2.2);
 \foreach \q in {1,...,7}{
  \pgfmathtruncatemacro{\endnum}{2*\q}
  \foreach \p in {\q,...,\endnum}{
   \pgfmathtruncatemacro{\divisor}{gcd(\p,\q)}
   \ifnum\divisor=1
    \pgfmathsetmacro{\peak}{9.6*(\p/\q-1)}
    \pgfmathsetmacro{\heightq}{2.1/\q}
    \pgfmathsetmacro{\widthq}{.15/\q}
    \pgfmathsetmacro{\cutoff}{sqrt(\heightq/\floorline-1)}
    \fill[jade!12] ({\peak-\widthq*\cutoff},.10) --
     plot[domain=-\cutoff:\cutoff,samples=45,smooth]
       ({\peak+\widthq*\x},{\heightq/(1+\x*\x)})
       -- ({\peak+\widthq*\cutoff},.10) -- cycle;
    \draw[jade,line width=.65pt] plot[domain=-\cutoff:\cutoff,samples=45,smooth]
       ({\peak+\widthq*\x},{\heightq/(1+\x*\x)});
   \fi}}
\end{scope}
\draw[ink,line width=.55pt] (0,0)--(9.6,0);
\foreach \q in {1,...,7}{
 \pgfmathtruncatemacro{\endnum}{2*\q}
 \foreach \p in {\q,...,\endnum}{
  \pgfmathtruncatemacro{\divisor}{gcd(\p,\q)}
  \ifnum\divisor=1
   \pgfmathsetmacro{\peak}{9.6*(\p/\q-1)}
   \pgfmathtruncatemacro{\oddpair}{mod(\p,2)*mod(\q,2)}
   \ifnum\oddpair=1 \fill[ink] (\peak,0) circle (1.5pt);
   \else \filldraw[fill=white,draw=ink,line width=.5pt] (\peak,0) circle (1.33pt);\fi
  \fi}}
\foreach \p/\q in {1/1,5/4,4/3,3/2,5/3,7/4,2/1}{
 \node[ink,anchor=base,inner sep=0pt] at ({9.6*(\p/\q-1)},-.46)
  {$\ifnum\q=1 \p\else\frac{\p}{\q}\fi$};}
\draw[ink,thin] (.84,\floorline)--(1.37,.95)
 node[above,inner sep=2pt] {$(\log n)/n$};
% Inset. One unit of length is a = 1/(2 sqrt n) on both axes.
\begin{scope}[xshift=12.75cm,x=1.50cm,y=1.50cm]
 \fill[jade!12] (-1.51,0) -- plot[domain=-1.51:1.51,samples=81,smooth]
   (\x,{1/(1+\x*\x)}) -- (1.51,0)--cycle;
 \draw[jade,line width=.85pt] plot[domain=-1.51:1.51,samples=81,smooth]
   (\x,{1/(1+\x*\x)});
 \draw[ink,line width=.55pt] (-1.51,0)--(1.51,0);
 \draw[ink,dashed,thin] (1,0)--(1,.5);
 \fill[ink] (1,.5) circle (1pt);
 \draw[ink,<->,>=stealth,thin] (0,.035)--(0,.965) node[midway,left] {$a$};
 \draw[ink,<->,>=stealth,thin] (.015,.5)--(.97,.5) node[midway,below] {$a$};
 \filldraw[fill=white,draw=ink,line width=.5pt] (0,0) circle (1.3pt);
 \node[ink,anchor=base,inner sep=0pt] at (0,-.307) {$\frac32$};
 \node[ink,anchor=base,inner sep=0pt] at (1,-.307) {$\frac32+a$};
\end{scope}
\end{tikzpicture}
\caption{Model profile for $n=4096$ with $p/q\in[1,2]$ in place of
angles. Left, depths magnified by 14. Filled dots mark pole cusps.
Over all cusp types the squared heights sum to about $0.47/n$ for
$q=2,3$ and $0.46/n$ for $4\le q\le7$. Right, the peak at $3/2$
to scale, with height and half-width at half height $a=1/128$.}
\label{fig:profile}
\end{figure}

\lead{Smoothing at the local scale.}
A fixed smoothing width would blur the narrow peaks or give too
little analytic continuation at the wide ones. We choose the width
proportional to the smoothed value itself. The resulting function
$v\asymp w$ extends to each disk $|z-x|<c w(x)$ with
$|v(z)|\le Cw(x)$ there. Fix $\eta>0$ small and solve
\[
 t=\frac1{2\pi}\int_{-\pi}^{\pi}
     \frac{\sinh(\eta t)}{\cosh(\eta t)-\cos(z-y)} w(y)\,\dd y.
\]
On $|t-w(x)|\le w(x)/2$, $|z-x|\le\eta w(x)/4$, the kernel has mean one
and is bounded in modulus by $C\eta w(x)/((\eta w(x))^2+
\operatorname{dist}(x,y)^2)$. The mean follows by summing the
geometric series, since $\Re(\eta t)>|\Im z|$. In the factorization
$2\sinh((\eta t+i(z-y))/2)\sinh((\eta t-i(z-y))/2)$ of the denominator,
each factor has modulus bounded below by a constant times
$\eta w(x)+\operatorname{dist}(x,y)$, using $|\Im t|\le w(x)/2$. Thus the right side differs from $w(x)$
by at most $C\eta^\beta w(x)$ by \eqref{eq:growth}.

Choose $\eta$ so the error is less than $w(x)/8$. Rouch\'e's theorem
gives a unique simple root $t=v(z)$ in $|t-w(x)|<w(x)/2$, actually
within $w(x)/8$ of $w(x)$. It is real on the real axis by conjugation.
For nearby real centers the Lipschitz bound places either root in the
other uniqueness disk. The real branches therefore agree, and so do
their holomorphic extensions on overlaps.
In particular $|v'|\lesssim1$ and $|v''|\lesssim1/v$. Comparability with
$w$ and the derivative bound imply \eqref{eq:growth} also for $v$.

\subsection{Mapping the indented disk}
For a small fixed $\gamma>0$, let $\Phi$ be the Riemann map
\[
 \Phi:\D\longrightarrow\Omega=\{re^{ix}:0\le r<e^{-\gamma v(x)}\},
 \qquad \Phi(0)=0,\quad\Phi'(0)>0 .
\]
We estimate the displacement of the marks and the distortion of
the local scale at the boundary.
\begin{lemma}\label{le:chart}
Write $\Phi(e^{iy})=e^{-\gamma v(x)+ix}$, with $x=x(y)$.
Uniformly for all large $n$, we have $x'\asymp1$ and
$|x''|\lesssim 1/v(x)$. The map $\Phi$ extends analytically to the
disk of radius $c v(x)$ about $e^{iy}$, with bounded derivative.
On each fixed compact subset of $\D$ we have
$G_{\D}-G_\Omega=O((\log n)/n)$,
with pole at 0 and the difference extended there by continuity.
\end{lemma}
\begin{proof}

Let $P[v]$ be the Poisson extension to $\D$. Lipschitz continuity gives
$P[v](e^{-\gamma v(x)+ix})\gtrsim v(x)$ by integrating over an arc of
length comparable to $v(x)$. Also $P[v](z)\lesssim v(x)$ whenever
$|z-e^{ix}|\le C_1v(x)$ for fixed $C_1$, by \eqref{eq:growth} and the
Poisson kernel estimate
$\int_{-\pi}^{\pi}|t|^\beta P_r(t)\,\dd t\lesssim(1-r)^\beta$
for $\beta<1$. Thus comparison at the boundary gives
\begin{equation}\label{eq:barrier}
 -\log|z|-C_2\gamma P[v](z)\le G_\Omega(z)\le-\log|z|.
\end{equation}
The constants can be chosen independent of sufficiently small $\gamma$.
At any fixed interior compact set the difference of Green functions is
$O((\log n)/n)$, by the mean bound.

\lead{Local scale.} At $\zeta=e^{-\gamma v(x)+ix}$ let $v_0=v(x)$.
For uniform analytic charts on scale $v_0$, observe that the parametrization
$z\mapsto e^{-\gamma v(z)+iz}$ has derivative bounded above and away from
zero and second derivative $O(1/v_0)$ on a smaller disk.
After rotation and rescaling by $v_0$ this gives a graph on a fixed
interval with bounded second derivative. No other branch enters a
sufficiently small such chart since the parameter on the real axis is
the polar angle and the radius tends uniformly to 1. A tangent ball
of radius $\ell v_0$ therefore fits inside $\Omega$ for fixed small
$\ell>0$ independent of small $\gamma$. Its center has radial depth at least $\ell v_0/2$, since the inward normal
differs from the inward radius direction by $O(\gamma)$. By \eqref{eq:barrier}, choosing $\gamma$ small compared
with $\ell$ gives $G_\Omega\gtrsim v_0$ at that center. Harnack's inequality gives the same bound on the
concentric half-ball. On the intervening annulus, compare with
$c_0 v_0\log(\ell v_0/|z-z_c|)$, where $z_c$ is the center. At tangency
this bounds the inward normal derivative below by $c_0/\ell$.

On the other hand $G_\Omega=O(v_0)$ locally by \eqref{eq:barrier}.
Odd reflection in the analytic chart and interior estimates give first
and second derivatives $O(1)$ and $O(1/v_0)$. Locally $-\log\Phi^{-1}$
is the analytic function with this real part, up to an imaginary
constant. Thus $\Phi^{-1}$ extends with the same derivative bounds, and
$|(\Phi^{-1})'(\zeta)|=|\nabla G_\Omega(\zeta)|\gtrsim1$.
On a disk of radius $c_1 v_0$ about $\zeta$ its derivative varies by
less than half its central modulus. Integration along chords gives
injectivity, and the image contains a disk of radius $c v_0$ about
$e^{iy}$. Local inversion gives the required extension of $\Phi$. The extensions
agree on overlaps since intersecting disks centered on the unit circle
also intersect inside it. This yields a single collar. Differentiating the boundary
correspondence gives the stated estimates on $x'$ and $x''$.
\end{proof}

Thus $u(y)=v(x(y))$ satisfies~\eqref{eq:growth},
$|u'|\lesssim1$, $|u''|\lesssim1/u$, $n u\gtrsim\log n$ and
its mean is $\av{u}=O((\log n)/n)$.

\subsection{Control on the two contours}
Put $F=h\circ\Phi$. For some constant $a>0$ this function extends to
the closed region bounded by $\Gamma(y)=(1+a u(y))e^{iy}$, and
\begin{equation}\label{eq:margins}
 |F(\Gamma(y))|\le e^{Cnu(y)},\quad
 \min\{|F(e^{iy})|,|1-F(e^{iy})|\}\ge e^{-Cnu(y)} .
\end{equation}
The outer contour $\Gamma$ in the parameter plane still maps strictly
inside the disk of $h$. For $0\le t\le a u(y)$,
\[
 |\Phi((1+t)e^{iy})|\le e^{-\gamma u(y)}+C a u(y)
                \le 1-(\gamma/2-Ca)u(y)<1
\]
when $a$ is sufficiently small compared with $\gamma$.
The image has depth comparable to $\gamma v(x)$ and angular displacement
from $x$ at most $C a v(x)$.

For $q_j\le Q_n$, the corresponding
term of \eqref{eq:height} is $O(nv(x))$. If $v(x)\gtrsim a_j$ use the
depth alone, since $1/q_j^2=n a_j^2$. Otherwise $v(x)$ is a small
fraction of $a_j$ and the angle stays at least a constant times $a_j$
from the cusp by the definition of $w$. In this case the height term
is $O(v(x)/(q_j^2 a_j^2))$. For $q_j>Q_n$, use
$1/(q_j^2 v(x))\le (\log n)^2/(n v(x))\lesssim n v(x)$. This proves \eqref{eq:margins}.

\subsection{Interpolation with a variable error bound}\label{sec:nodal}
To offset~\eqref{eq:margins}, the nodal polynomial must be small
on the circle and large on $\Gamma$, at rates set by $u(y)$.

\begin{lemma}\label{le:nodal}
For any fixed $A>0$ there is a polynomial $W$ of degree
$O_A(n)$ with all roots on the unit circle and
\begin{equation}\label{eq:nodes}
     \log |W(e^{iy})|\le -A n u(y),\qquad
     \log |W(\Gamma(y))|\ge A n u(y).
\end{equation}
\end{lemma}
\begin{proof}
First prescribe the logarithmic potential of a continuous distribution
of roots. The kernel $\log|1-e^{it}|$ has Fourier coefficients
$-1/(2|k|)$ for $k\ne0$ and mean zero. To obtain boundary values
$-Anu$ up to a constant, we therefore use the multiplier $|D|$
with symbol $|k|$.

For positivity of the density it will suffice that
$\|\,|D|u\,\|_\infty=O(1)$. In its singular integral with kernel
$1/(4\sin^2(t/2))$ against the second difference
$2u(y)-u(y+t)-u(y-t)$ and measure $\dd t/(2\pi)$, use $Ct^2/u(y)$
for $|t|<c u(y)$ and $C u(y)^{1-\beta}|t|^\beta$ elsewhere.
Both integrals are bounded, as $\beta<1$.

With $N=\lceil K n\rceil$ and $K$ sufficiently large, the measure
\[
              \dd\nu=(N+2An|D|u)\,\dd y/(2\pi)
\]
has density between $N/2$ and $2N$ relative to normalized arclength.
Its mass is $N$ since $|D|u$ has mean zero.
For $U(z)=\int\log|z-e^{iy}|\,\dd\nu(y)$, the Fourier expansion gives
\[
 U(e^{iy})=-An(u(y)-\av{u}),\qquad
 U(re^{iy})=N\log r-An(P_{1/r}u(y)-\av{u}),\quad r>1,
\]
where $P_s$ is the Poisson operator at radius $s$.

Now replace the distribution by $N$ roots. Partition the circle
into consecutive arcs $I_j$ of $\nu$-mass one.
On a real lift of each arc take its angular barycenter
$b_j=\int_{I_j}t\,\dd\nu(t)$. The monic polynomial $W_0$ with roots
$e^{ib_j}$ satisfies
\[
 \log|W_0|-U\le C_3\quad (|z|=1),\qquad
 \bigl|\log|W_0|-U\bigr|\le C_3\quad (|z|\ge1+1/N).
\]
Here $C_3$ is absolute. To see the gain from the barycenters, set
$\phi_z(t)=\log|z-e^{it}|$. The linear term of its Taylor expansion
at $b_j$ integrates to zero. The arcs have length between $\pi/N$ and
$4\pi/N$ and $|\phi_z''(t)|\le |z|/|z-e^{it}|^2$. Hence the error
on an arc at angular distance comparable to $k/N$ from $\arg z$ is
$O(k^{-2})$, summable over all but a bounded number of nearest arcs.

For these remaining arcs and $|z|\ge1+1/N$ the same argument uses
$|\phi_z''|\le2N^2$. If $|z|=1$, put $s=N(t-\arg z)$ on nearby lifts.
The rescaled measure has bounded density and bounded support. Since
$\log|s|$ is locally integrable, the integral on each such arc is at
least $-\log N-O(1)$, while the node contributes at most
$-\log N+O(1)$. This proves the upper bound on the circle, including the roots.

Take $W=e^{-An\av{u}-C_3}W_0$. The first bound in~\eqref{eq:nodes}
follows at once. At $r=1+a u(y)$ we have $r-1\ge1/N$ for large $n$,
and~\eqref{eq:growth} gives $P_{1/r}u(y)\lesssim u(y)$. Hence
\[
  \log|W(re^{iy})|\ge N\log r-An P_{1/r}u(y)-2C_3\ge An u(y)
\]
for large fixed $K$ and then large $n$, since $n u\gtrsim\log n$.
\end{proof}

\lead{Preserving the marks.}
Let $a_0$ be the double zero and $b_0$ the simple $1$-point of $F$.
Put $W_1(z)=(z-a_0)^2(z-b_0)W(z)$. The extra factor is bounded above
and away from zero on both contours. Interpolate $F$ at the zeros of
$W_1$, matching the derivative at $a_0$. The resulting polynomial
$P$ has degree at most $N+2$, and for $|z|\le1$,
\[
 F(z)-P(z)=\frac{W_1(z)}{2\pi i}\int_\Gamma
          \frac{F(\zeta)}{W_1(\zeta)(\zeta-z)}\,\dd\zeta .
\]
Since $|u'|\lesssim1$, the contour has bounded length. Its distance
from the circle is $\gtrsim(\log n)/n$. Estimating the quotient at each $\zeta=\Gamma(t)$, before taking
the maximum, gives
$|F(\zeta)/W_1(\zeta)|\lesssim e^{-(A-C)nu(t)}$ and hence
\[
 |F(e^{iy})-P(e^{iy})|
 \lesssim \frac{n}{\log n}\,e^{-Anu(y)} e^{-(A-C)n\min u}.
\]
Choose $\eta,\gamma,a$ successively small, then $A,K,n$ successively
large. Since $n\min u\gtrsim\log n$, the error is smaller than both
margins. Rouch\'e's theorem preserves both counts, so the interpolated
marks $a_0,b_0$ account for all of them.

\begin{proof}[Proof of Theorem~\ref{th:degree}]
By~\eqref{eq:barrier}, both moduli are at most $\mu+O((\log n)/n)$.
Taking $n\asymp d$ with $N+2\le d$ matches the lower bound of
\S\ref{sec:cost}. For the other two classes, \S\ref{sec:area} and
\S\ref{sec:rational} give $c/d\le V_d-\mu\le R_d-\mu\le C/d$,
with Belyi maps realizing the upper bound.
\end{proof}

\section{Two applications}\label{sec:applications}

\subsection{Two prescribed locations}
Prescribing zeros and $1$-points arises in simultaneous
stabilization~\cite[pp.~9--10]{Econtrol}. For two locations,
rational functions and polynomials suffice when their pseudohyperbolic
separation exceeds $s$~\cite[Theorem~1.6]{BE}. We quantify the
degree required as the separation decreases to $s$.

\begin{cor}\label{cor:locations}
For $\mu<t<1$ let $N_R(t),N_P(t)$ be the least rational and polynomial
degrees for functions holomorphic in $\D$ with just a double zero at
$-t$ and a simple $1$-point at $t$. As $t\downarrow\mu$,
\[
 N_R(t)\asymp\frac1{t-\mu},\qquad
 N_P(t)\asymp\frac{\log(1/(t-\mu))}{t-\mu}.
\]
\end{cor}
\begin{proof}
Center the rational maps by a disk automorphism. The marks then lie
at $\pm r$ with $r$ no larger than the original radius. For polynomials
replace $w$ in \S\ref{sec:upper} by its maximum over reflections and
half-turns. All estimates persist for this maximum of four profiles.
Uniqueness in the Poisson smoothing preserves both symmetries, so
$\Phi$ is real and odd and $\Phi^{-1}(\pm\mu)=\pm r$.

In either case take $r<t$ and precompose with $z\mapsto(r/t)z$.
This moves the marks to $\pm t$ without introducing others. Invert
the estimates of Theorem~\ref{th:degree}, using
$\log d\asymp\log(1/(t-\mu))$ when $d\asymp\log(1/(t-\mu))/(t-\mu)$.
\end{proof}

\subsection{Landau's derivative inequality}
For $w\in X$ let $L_d^R(w)$ and $L_d^P(w)$ be the suprema of
$\lambda_X(w)|f'(0)|/2$ over rational maps and polynomials, respectively,
of degree at most $d$ mapping $\D$ into $X$ with $f(0)=w$.
Among all holomorphic maps into $X$ a universal cover attains the supremum one.

\begin{prop}\label{prop:landau}
As $d\to\infty$, uniformly on compact subsets of $X$,
\[
  1-L_d^R(w)\asymp d^{-1},
  \qquad
  1-L_d^P(w)\asymp (\log d)/d .
\]
The deficits $K-K_d^R,K-K_d^P$ have the same respective orders,
where $K,K_d^R,K_d^P$ are the optimal constants in
\[
 |f'(0)|\le 2|f(0)|\big(\,|\log|f(0)||+K\big)
\]
for all holomorphic $f:\D\to X$ and for the two restricted classes.
\end{prop}

\begin{proof}
Here no merging is needed. For a universal cover $H:\D\to X$ with $H(0)=w$, each competitor
lifts directly as $H\circ\omega$ with $\omega(0)=0$. Its normalized
derivative is $|\omega'(0)|$. Apply \S\ref{sec:area} with $d$ in place
of $d+2$, and for polynomials \S\ref{sec:cost} with $\chi$ a rotation
and no interior roots.

For uniformity write $H=\Lambda\circ\tau$ with $\tau:\D\to\HH$
M\"obius. Finitely many local inverses let us choose $\tau(0)$ in a
fixed compact set. Use $\tau$ for $|\tau|\le2$ and $-1/\tau$ for
$|\tau|\ge1$, including infinity. Since $\Lambda(-1/\tau)=1-\Lambda(\tau)$,
\eqref{eq:height} holds uniformly in both enlarged charts. A fixed
subinterval of $(1,2)$ gives~\eqref{eq:radial} and cusp separation.

For rational maps refine the three sides of one Farey triangle as
in \S\ref{sec:rational}, without side pairings. Fixed modular maps $S_j$
send the exterior arcs to unit intervals, on which the derivatives of
$\tau^{-1}\circ S_j^{-1}$ are uniformly bounded. Thus the retained
polygons eventually contain all the chosen lifts. Reflection of
$H\circ\psi_M$ gives degree $O(M^2)$, and its normalized derivative is
$\psi_M'(0)=1-O(M^{-2})$ by~\eqref{eq:green} at 0.

For polynomials apply \S\ref{sec:upper} to $H$. Use the factor $z^2$
to interpolate value and derivative at 0. Rouch\'e preserves omission
of 0 and 1, and~\eqref{eq:barrier} gives $-\log\Phi'(0)=O((\log n)/n)$.

\lead{The optimal additive constant.}
The sharp value is
$K=1/\lambda_X(-1)=\Gamma(1/4)^4/(4\pi^2)\simeq4.377$,
by Hempel, Lai and Jenkins~\cite{H,L,J}. Put $B(w)=1/(|w|\lambda_X(w))$.
For $j=R,P$, we have
$K_d^j=\sup_{w\in X}\{B(w)L_d^j(w)-|\log|w||\}$.
The unrestricted objective $B(w)-|\log|w||$ tends to $\log16<K$ at 0 and infinity by the
modular expansion $\Lambda(\tau)=16q+O(q^2)$, $q=e^{\pi i\tau}$,
and inversion~\cite[(23.17.4), (23.18.1)]{DLMF}. Indeed for $w=\Lambda(\tau)\to0$ in
this cusp, $B(w)=\Im\tau\,|\Lambda'(\tau)/\Lambda(\tau)|
=\log(16/|w|)+o(1)$. At 1 the limit is zero.

Since $L_d^j\le1$, all three objectives stay below $K$ by a fixed
amount outside some compact set $E\subset X$ containing $-1$.
On $E$ we have $B\asymp1$, so the uniform estimates give the lower
bounds for both deficits. Testing at $-1$ gives the upper bounds.
\end{proof}

\section{Concluding remarks}

Let $R_d^{\mathrm B}$ be the infimum defining $R_d$ restricted to Belyi
maps. Eremenko~\cite[item~4]{Eq} predicts $R_d^{\mathrm B}=R_d$.
Even if equality fails for some degrees, is
$R_d^{\mathrm B}-\mu\sim R_d-\mu$ as $d\to\infty$?

How much of Proposition~\ref{prop:landau} depends on the geometry of
the omitted set? For a fixed finite $E\subset\C$ with $|E|\ge2$, do
the derivative deficits for $\D\to\C\setminus E$ still have orders
$1/d$ and $(\log d)/d$, locally uniformly in the prescribed value?
The area bound persists. A first test is $E=\{0,1,a\}$ with $a\notin\R$.
The four punctures $0,1,a,\infty$ lie on no common generalized circle,
so the reflection construction in \S\ref{sec:rational} no longer applies.

\appendix
\section{A bound for the separation of the marks}\label{app:separation}

We prove $s<0.0508$ as needed in Lemma~\ref{le:word}. Following
Bergweiler and Eremenko~\cite[\S\S7--8]{BE}, we express $s$ in terms
of harmonic measure. The right half of the fundamental polygon of
$\pi_0$ in \S\ref{sec:polygon} is
\[
 G=\{\tau\in\HH:0<\Re\tau<2,\ \Re(1/\tau)<1\}
\]
with the other half given by reflection in the imaginary axis.
We claim that $\pi_0$ takes $G$ onto the upper half-disk. Indeed,
$J(\tau)=-\bar\tau$ descends to conjugation since it fixes the two
filled punctures. The other two geodesic reflections are $B^{-1}J$
and $A^2J$, so the three geodesic sides project into the diameter.
No two interior points of the polygon are equivalent, so the two
halves give the two half-disks. The side from $\infty$ to 0 runs from
$-\mu$ to $\mu$, fixing the orientation. Thus the boundary correspondence
takes $\infty,0,1,2$ to $-\mu,\mu,1,-1$, respectively.

Continue $\pi_0$ across $(1,2)$ by $1/\overline{\pi_0(\bar\tau)}$.
The reflected copy maps to the exterior of the semicircle in $\HH$.
In the variable $w=\tau/\sqrt2$ the doubled domain is
\[
 \Omega=\{w:0<\Re w<\sqrt2,\ \Re(1/w)<\sqrt2\}.
\]
Its circular wall touches the imaginary axis at 0. The upper and
lower approaches to 0 and infinity distinguish four prime ends,
$\infty_+,0_+,0_-,\infty_-$. Their images are
$-\mu,\mu,1/\mu,-1/\mu$, respectively. Inversion $w\mapsto1/w$
interchanges the first end with the third and the second with the
fourth. It therefore corresponds to $z\mapsto-1/z$ in $\HH$, so
its fixed point $w=1$ maps to $i$. The circular and vertical walls
interchanged by inversion map to $[\mu,1/\mu]$ and its negative.
Their combined harmonic measure $H$ satisfies
\[
 H(1)=\frac2\pi\int_\mu^{1/\mu}\frac{\dd t}{1+t^2}
      =1-\frac4\pi\arctan\mu,\qquad
 s=\sin\bigl(\pi(1-H(1))/2\bigr).
\]
To minorize $H$, start with the inversion-invariant function
$\Re(w+1/w)$ and adjust its values along the walls. Put
\[
 V(w)=\Re\left[0.64816(w+w^{-1})
 -1.31467\left(\frac{w}{9-w^2}+\frac{w}{9w^2-1}\right)\right].
\]
Both $\Re w$ and $\Re(1/w)$ are bounded by $\sqrt2$ and the correction
has no pole on $\overline\Omega$, so $V$ is bounded. On the vertical
wall put $w=\sqrt2+it$ and $x=t^2$. Direct calculation gives
\[
 0.7071-\frac{V(w)}{\sqrt2}
  =\frac{L(x)}{50000(x+2)(x^2+22x+49)(81x^2+342x+289)},
\]
where
\[
 L(x)=4998+453359x+5522204x^2-2137066x^3-621018x^4+238707x^5.
\]
Both $L(17/6+y)$ and $(1+y)^5 L(17/(6(1+y)))$ have positive coefficients.
These substitutions cover $x>0$ for $y\ge0$, and $L(0)>0$.
Thus $V\le0.7071\sqrt2<1$ on both walls. On the imaginary sides it
vanishes. The four ends have harmonic measure zero. Hence $H(1)\ge V(1)=0.9676525$ by the maximum
principle, giving $s<0.0508$ by $\sin t\le t-t^3/6+t^5/120$ at $t=0.0323475\pi/2$.

\lead{Checking the numerical comparisons.}
For $1\le x\le2$, put $t=(x-1)/(x+1)$. Truncating
$\log x=2\sum_{j\ge0}t^{2j+1}/(2j+1)$ after $t^{23}$ costs at most
$2t^{25}/(25(1-t^2))$. This suffices for \S\ref{sec:counts} after
reduction by powers of two. For $\arctan$ use the alternating series
through degree 39, reducing $1/2<x<1$ by the subtraction formula at 1.
In~\eqref{eq:star} use $1+\sqrt{1-r^{2k}}\ge 2-r^{2k}$.

\section*{AI statement}
GPT-6.3 Astra contributed to the proofs and exposition, and Claude Opus 5.5 and Gemini 4 Neon assisted with mathematical review.
The author takes full responsibility for all mathematical results and
the contents of this manuscript.


\begin{thebibliography}{JWY}
\raggedright
\bibitem[AB]{AB} L. Ahlfors and L. Bers,
\href{https://doi.org/10.2307/1970141}{Riemann's mapping theorem for variable metrics},
\emph{Ann. of Math.} (2) \textbf{72} (1960), 385--404.
\bibitem[B1]{Batra04} P. Batra,
\href{https://doi.org/10.1080/02781070412331298615}{On small circles containing zeros and ones of analytic functions},
\emph{Complex Variables Theory Appl.} \textbf{49} (2004), 787--791.
\bibitem[B2]{Batra} P. Batra,
\href{https://doi.org/10.1007/BF03321629}{On Gol'dberg's constant $A_2$},
\emph{Comput. Methods Funct. Theory} \textbf{7} (2007), 33--41.
\bibitem[BE]{BE} W. Bergweiler and A. Eremenko,
\href{https://doi.org/10.1007/s11854-013-0012-3}{Gol'dberg's constants},
\emph{J. Anal. Math.} \textbf{119} (2013), 365--402.
\href{https://arxiv.org/abs/1111.2296v1}{arXiv:1111.2296v1}.
\bibitem[BRS]{BRS} V. D. Blondel, R. Rupp and H. S. Shapiro,
\href{https://doi.org/10.1080/17476939508814848}{On zero and one
points of analytic functions}, \emph{Complex Variables Theory Appl.}
\textbf{28} (1995), 189--192.
\bibitem[D]{Dubinin} V. N. Dubinin,
\href{https://doi.org/10.1070/RM1994v049n01ABEH002002}{Symmetrization
in the geometric theory of functions of a complex variable}, \emph{Russian Math. Surveys}
\textbf{49} (1994), no.~1, 1--79.
\bibitem[E1]{Es} A. Eremenko,
\href{https://www.math.purdue.edu/~eremenko/dvi/simulstab.pdf}{Simultaneous stabilization},
undated problem sheet. Accessed 12 December 2026.
\bibitem[E2]{Eq} A. Eremenko,
\href{https://www.math.purdue.edu/~eremenko/dvi/goldconst.pdf}{Goldberg's constant and its relatives},
problem sheet, version of 16 October 2026.
\bibitem[E3]{E26} A. Eremenko,
On a class of meromorphic functions with three singular values,
\href{https://arxiv.org/abs/2610.40202v1}{arXiv:2610.40202v1} (2026).
\bibitem[E4]{Econtrol} A. Eremenko, Simultaneous stabilization, avoidance and Goldberg's constants,
\href{https://arxiv.org/abs/1208.0778v2}{arXiv:1208.0778v2} (2012).
\bibitem[G]{Goldberg} A. A. Goldberg, On a theorem of Landau's type,
\emph{Teor. Funktsi\u{\i} Funktsional. Anal. i Prilozhen.}
\textbf{17} (1973), 200--206 (Russian).
\bibitem[H]{H} J. A. Hempel,
\href{https://doi.org/10.1112/jlms/s2-20.3.435}{The Poincar\'e metric on
the twice punctured plane and the theorems of Landau and Schottky},
\emph{J. London Math. Soc.} (2) \textbf{20} (1979), 435--445.
\bibitem[J]{J} J. A. Jenkins,
\href{https://doi.org/10.4153/CJM-1981-045-1}{On explicit bounds in
Landau's theorem. II}, \emph{Canad. J. Math.} \textbf{33} (1981), 559--562.
\bibitem[JWY]{JWY} X. Ji, L. Wang and W. Yu,
The exact stabilizability threshold for the Belgian chocolate problem,
\href{https://arxiv.org/abs/2611.38786v1}{arXiv:2611.38786v1} (2026).
\bibitem[L]{L} W. T. Lai,
The exact value of Hayman's constant in Landau's theorem,
\emph{Sci. Sinica} \textbf{22} (1979), no.~2, 129--134.
\bibitem[ML]{ML} Muhan Liu,
\href{https://zenodo.org/records/24108157}{An analytic solution to
the generalized Belgian chocolate problem}, Zenodo (2026),
\href{https://doi.org/10.5281/zenodo.24108157}{doi:10.5281/zenodo.24108157}.
\bibitem[N]{DLMF} NIST Digital Library of Mathematical Functions,
\href{https://dlmf.nist.gov/23.17}{\S23.17} and
\href{https://dlmf.nist.gov/23.18}{\S23.18}.
\end{thebibliography}
\end{document}